\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=29mm,top=27mm,bottom=29mm,headheight=14pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{19,67,92}
\definecolor{teal}{RGB}{8,100,92}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=teal,urlcolor=teal,
 pdftitle={Relative Hopf fillings and a rotation concordance over SO(5)},
 pdfauthor={Nuutti Kuosa}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\HH}{\mathbb H}
\newcommand{\CP}{\mathbb C P}
\newcommand{\RP}{\mathbb R P}
\newcommand{\HP}{\mathbb H P}
\newcommand{\eps}{\varepsilon}
\newcommand{\A}{\mathcal A}

\newcommand{\ii}{\mathbf i}
\newcommand{\jj}{\mathbf j}
\newcommand{\kk}{\mathbf k}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\title{\vspace{-2em}\bfseries\LARGE Relative Hopf fillings and a rotation\\[3pt]
concordance over $\SO(5)$}
\author{\href{https://orcid.org/0009-0003-4770-6289}{Nuutti Kuosa}}
\date{\small 27 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct a fibre-transverse concordance between the product
and graph foliations on $\SO(5)\times\R^5$. We also give a
relative extension over the eight-disk for the framed pullback
of any jointly $C^2$ transverse lift of the quaternionic line
plus a real line on $\HH P^1$. The original charts and their transitions remain
unchanged on an outer collar. The main geometric step uses two
opposite coordinate flags on $\C P^4$. The two resulting punctures
admit a comparison over a six-dimensional space, and one cylinder
fills them together. A different circle quotient supplies the
second half of the rotation concordance. We give a recursive
$C^2$ construction with derivative error estimates and distinguish
the additional inputs for higher regularity. An application
retains a prescribed chain of seventeen charts on a fixed
transverse ball.
\end{abstract}

\section{The boundary value problem}\label{statement}

Put $G=\SO(5)$ and $I=[0,1]$. For each $a\in\R^5$ the two graphs
$y=a$ and $y=ga$ over $G$ are leaves of the product and rotation
foliations, respectively. Hurder's Problem F.5.4 in
\cite[pp.~11--12]{List} asks for an explicit foliation connecting
these families through a product with $I$, everywhere transverse
to the fibres over $G\times I$. We also impose the framing in
\cite[Problem~14.4]{Hurder}. Replacing $t$ by $1-t$ gives
the order of the ends in that formulation.

Here \emph{explicit} means that the construction specifies the
charts and gives error bounds for evaluating them. In rank four
the immersion blocks of \cite{K4} give a finite chain of formulas.
In rank five the local filling uses a convergent infinite product.
Section~\ref{bounds} gives a stopping rule for approximation.
The exact overlap identities hold for the limit and need not
hold for a finite truncation.

\begin{theorem}\label{main}
There is a jointly $C^2$ foliation of codimension five on
$G\times I\times\R^5$ transverse to every fibre over $G\times I$.
On product collars of the ends its level maps are
\[
                        y\qquad\text{and}\qquad g^{-1}y .
\]
The standard vertical frame induces a framing of the normal
bundle. The construction specifies the charts by recursion,
local inversions, searches on compact sets and limits of products
on disjoint supports. Section~\ref{bounds} gives approximation
bounds. We give no complexity bound or complete list of subdivisions.
\end{theorem}

Joint regularity refers to the transverse submersions in all
variables. Transversality guarantees a local lift of each base
path. It imposes no global completeness condition on this lift.

\subsection{The relative problem}

A \emph{lift} of a real vector bundle will mean an atlas of
fibre-transverse submersions near its zero section, with the
fixed transition rule of Section~\ref{transfer}. Let
$\gamma_{\HH}$ be the tautological right quaternionic line on
$\HP^1$, and put $\xi=\gamma_{\HH}\oplus\eps^1$, where $\eps^j$
is a trivial real bundle of rank $j$. For $w\in S^7\subset\HH^2$
the frame
\[
  \psi(w)(v,z)=(wv,z),\qquad (v,z)\in\HH\oplus\R ,
\]
is an isometry onto $\xi_{[w]}$. A lift $\A$ of $\xi$ induces
framed charts $G_i(w,v,z)$ on the preimages of its domains.
The next result specifies which data can be kept throughout the
passage from a boundary atlas to an extension.

\begin{theorem}\label{relative}
For any jointly $C^2$ lift $\A$ of $\xi$, these charts extend
from $S^7$ over $D^8$ on a common positive fibre radius. Writing
a point of the disk as $rw$, one may arrange the following.
\begin{enumerate}
\item On $3/4\le r\le1$ the charts are precisely $G_i(w,v,z)$
with their original changes of coordinates.
\item On $r\le1/4$ one may use the single chart $(v,z)$.
\item If the input is defined for $|y|<S$ in orthonormal frames,
the full open input radius $S$ can be retained on the disk.
For any prescribed $R<S$ one can keep the formulas on $|y|\le R$
when passing to the whole fibre.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{prescribed}
For the chain of sixteen immersion blocks of
\cite[Theorem~7.1]{K4}, with the normalization in
Appendix~\ref{seed}, the disk extension retains the seventeen
Hopf charts and their transitions for $3/4\le r\le1$, $|y|<1$.
On $D^8\times\R^5$ after the radial substitution of
Section~\ref{retain} these formulas can still be kept for
$3/4\le r\le1$, $|y|\le1/2$.
\end{corollary}

The corollary uses the immersion and spin estimates of \cite{K4}.
Both theorems are independent of this example. In particular,
a lift of $\xi$ needed to start Theorem~\ref{main} can be
constructed on $\HP^1$ by Corollary~\ref{cells}.

\subsection{Relation to previous work}

The null-homotopy of the rank-five frame orbit was obtained
in \cite[Theorem~1.1]{K5}. Its consequences for spherical
composites are discussed in \cite[\S6.1]{K5}. The bundle
lifting theorem of \cite[Theorem~1.2]{K5} also applies to an
oriented rank-five bundle in dimension eight. In particular it
gives abstract lifts both for the bundle in Proposition~\ref{two}
and for the quaternionic line plus a real line on $\HH P^2$.
To accommodate a given lift on $\HH P^1$ one still needs a
concordance there. We give chart formulas that preserve the
specified germs on a collar and recover the prescribed radius.

Here the one-line lift on $\CP^4$ is adapted from
\cite[Theorem~2.1]{K5}. We give its formula and derive the
two-line lift using the flags below. The local procedure
adapts the graph pullback and interlaced jumps from
\emph{Fragmentation at a spatial level} in \cite{Shin},
including the use of passive collars in \emph{A slab with one
free end}. Our cubical subdivision uses $N=p+1$ walls.
We prove the filling statement here. Neither the frame-orbit
conclusion of \cite{K5} nor a general connectivity theorem
is needed.

For $q\ge2$ the existence range in Corollary~\ref{cells}
corresponds to classical $(q+1)$-connectivity of the framed
Haefliger space in class $C^2$, since $2\ne q+1$. See
\cite{Haefliger,Mather,Thurston} and
\cite[Theorem~4.3]{Classifying}. Our relative filling keeps
an entire fibre box, with positive widths for the passive
collars. Lemma~\ref{word} also controls derivatives along the
path. For clarity, $p$ denotes a base dimension in the filling
argument and a unit quaternion in the Hopf formulas.

\subsection{Where the dimension is saved}

Write $L$ for the tautological complex line on $\CP^4$ and
$L_{\R}$ for its underlying plane. Denote by $T(p,q)$ the
extension of a transverse atlas on the parameter sphere $S^p$
in fibre rank $q$. Our local method gives $T(p,q)$ for
$p\le q+1$, $q\ge2$. A direct appeal to $T(7,5)$ for the
Hopf boundary would exceed that range.

The first reduction uses the right circle on $S^7$. On the
quotient $\CP^3$ the pullback of $\xi$ becomes
$L_{\R}\oplus L_{\R}\oplus\eps^1$. Once this two-line bundle
has a lift on $\CP^4$, comparison of the two lifts requires
only a six-dimensional base. Pulling back the comparison and
using the top cell of $\CP^4$ fills the given $S^7$ once.

The key step is therefore to produce that lift over $\CP^4$.
Two opposite flags define it off two points. The resulting
small sphere data are related by an orientation reversal and
a concordance pulled back from a comparison in dimension six.
We fill the two holes in one cylinder. This avoids taking a
multiple of the required sphere class.

For the other half of the rotation problem we use the quotient
$\SO(5)/\Sp(1)$ and a circle acting on rows. This gives another
copy of $\CP^3$ and the one-line bundle, pulled back by a
coordinatewise squaring map. The two constructions have a common
framed atlas on their seam. A rotation-equivariant radial map
then extends the concordance to all of $\R^5$.

\begin{center}
\begin{tabular}{@{}lll@{}}
\hline
Step & Parameter space & Required input\\
\hline
Plane lift & $\CP^2$ & $T(1,2),\,T(3,2)$\\
Two punctures & $\CP^4\setminus\{p_+,p_-\}$ & Plane and one-line lifts\\
One cylinder & Two framed seven-spheres & Comparisons up to $T(6,5)$\\
First cone & Right circle quotient & Two-line lift on $\CP^4$\\
Second cone & Left circle quotient & One-line lift on $\CP^4$\\
\hline
\end{tabular}
\end{center}

\paragraph{Reading the proof.}
Sections~\ref{transfer}--\ref{paths} establish the local
procedure, including the last two-dimensional problem in one
active fibre coordinate. For the geometric construction one may
first read the statements of Proposition~\ref{fill} and
Corollary~\ref{cells} and proceed to Sections~\ref{flags}--\ref{cones}.
Section~\ref{bounds} gives the data needed for computation.
The full list of subdivisions has not been generated.
For each $0\le\alpha<1$, the modified placement of copies in
Section~\ref{regularity} gives $C^{2,\alpha}$ regularity.
The plane step prevents deducing the higher range from the
rank-five estimates alone. The smooth argument there uses
\cite[Proposition~2]{HRT}. Appendices~\ref{newton} and
\ref{anglesred} give an alternative quantitative iteration and
a reduction of the six-dimensional cube to eight half-prisms
and one square problem. These refinements are optional for
the $C^2$ theorems.

\setcounter{tocdepth}{1}
\begingroup
\makeatletter
\renewcommand*\l@section[2]{%
  \addvspace{.36em}%
  \@dottedtocline{1}{0pt}{1.85em}{\bfseries #1}{#2}}
\makeatother
\tableofcontents
\endgroup

\section{Atlases, relative smoothing and cell attachment}\label{transfer}

A transverse chart in a bundle $E\to Z$ of rank $q$ is a map
$K(b,x)$ on an open part of the total space with values in $\R^q$,
with $D_x K$ invertible in local bundle coordinates. On overlaps,
at each point, there must be a \emph{fixed} local $C^2$
diffeomorphism $T$ of $\R^q$ such that $K'=T\circ K$ on a common
neighbourhood in the base and fibre. We only need the germ of $T$.
It is unique, since $K$ on the single fibre already has open image
near the point. Inverses and the triple overlap law follow. The charts
cover a neighbourhood of the zero section. We may choose their
orientations consistently for oriented bundles by postcomposing with
reflections on separate patches. On a smooth base, jointly $C^2$
charts define a foliation by their local levels. In a fixed trivialization
we call an atlas horizontal where $x$ itself is an admissible chart.
In particular the atlas over a point is horizontal.

A concordance is such an atlas over a product with $I$, equal to the
specified end atlases on product collars. We use equality of atlases to
mean that all the charts are mutually compatible on the indicated
overlap. This lets us keep specified representatives themselves whenever
required. Substitution of $(f(b),A_b(x))$ in every chart, on the open
preimages of the domains, preserves all transitions. It preserves
vertical invertibility if $D_x A_b$ is invertible. When $f$ also
depends on $x$ we check the full vertical derivative separately.

\subsection{Continuous parameters}
On compact metric bases we also use charts which are continuous with
their first two fibre derivatives. The very same fixed transition rule
holds. In particular testing compatibility separately at each base
point would be insufficient. Continuous base substitutions and
continuous families of linear isomorphisms are allowed.

Suppose two such atlases agree on the intersection of two closed
pieces of a finite closed cover. At an intersection point use the
fixed transition on the intersection to postcompose one local chart.
The two representatives then agree on a relative neighbourhood in
the intersection for an open set of fibre variables. Shrink the domains
to a common neighbourhood and glue. The chart and both fibre
derivatives are continuous by closed pasting. Two resulting charts
have fixed transitions on each piece. Those transitions agree as
germs, by restriction to the common fibre and its open chart image.
They therefore give one transition after shrinking. This argument
also works with finitely many pieces, since closed pieces missing the
point can first be excluded and the germs from pieces meeting there
all agree. In particular it applies at corners.

\begin{lemma}[Relative smoothing]\label{smooth}
On a compact smooth manifold, possibly with boundary, with a smooth
Euclidean bundle, continuous
parameter charts can be replaced, after shrinking the radius, by jointly
$C^2$ charts. The replacement is connected to the original by a
continuous parameter concordance. It can be taken identical near a
closed set on a neighbourhood of which the charts are already jointly
$C^2$. The same statement holds in class $C^\infty$ when all fibre
derivatives are continuous and transitions are smooth.
\end{lemma}

\begin{proof}
Use a finite smooth partition of unity $\lambda_i$ on the base, with
supports in patches where $K_i$ is defined on a fixed ball. Use a smooth
cutoff $\zeta$ equal to one near the prescribed set and supported
where the charts are already regular. In smooth local orthonormal frames
put $A_i(b)=D_xK_i(b,0)$. Take $M\ge1$ bounding the norms of $A_i$
and $A_i^{-1}$ on the supports. Choose $r>0$ with
$\|D_xK_i(b,x)-A_i(b)\|<1/(16M)$ for $|x|\le r$ there.
Choose smooth $L_i(b)\colon\R^q\to E_b$ and $a_i(b)\in\R^q$
approximating $A_i^{-1}$ and $K_i(b,0)$ respectively within
$1/(16M)$ and $r/(8M)$. Local samples and finer partitions of
unity give these approximations. Define
\[
 B_b(x)=\zeta(b)x+(1-\zeta(b))
  \sum_i\lambda_i(b)L_i(b)\big(K_i(b,x)-a_i(b)\big).
\]
Since $\|L_i\|\le 2M$, we have
$\|D_xB_b-I\|\le 1/4$ and $|B_b(0)|\le r/4$.
For $|y|<r/2$, the map $x\mapsto x+y-B_b(x)$ is a contraction
of the closed $r$-ball into itself. Its fixed point $B_b^{-1}(y)$
is approached from zero to within $r4^{-m}$ after $m$ iterations.
The same estimates hold on the segment from $\id$ to $B$.

Use the new charts $K_i(b,B_b^{-1}(y))$. Near any chart point solve
for $z$ in
\[
 y=B_b(K_i(b,\cdot)^{-1}(z)).
\]
The right side is jointly $C^2$. In the sum all occurrences of
$K_j\circ K_i^{-1}$ are fixed transitions on small neighbourhoods.
Indices outside their closed supports can be discarded. The one term
involving $K_i^{-1}$ alone has its coefficient supported in the regular
region. The derivative in $z$ is invertible. The implicit function
theorem gives the required regularity, including the smooth variant.
The original transitions persist exactly. The segment mentioned above,
traversed with end collars, supplies the concordance.
\end{proof}

\subsection{The filling input and its consequences}
Use a closed rectangular fibre box $B$ in $\R^q$. All chart
requirements on $B$ hold on a neighbourhood, including at the
boundary. Designate $a\ge1$ coordinates as active. At the ends of the
other, passive, coordinates require horizontality on two-sided open
collars, including where other coordinates meet their endpoints.
There is no such condition on the active faces.

\begin{proposition}[Relative filling]\label{fill}
Let $q\ge2$ and $0\le p\le a+1$. A jointly $C^2$ atlas of this
type on $S^p\times B$ extends to $D^{p+1}\times B$, with the
original charts on a radial collar and a horizontal core.
The passive collars may narrow but retain positive width. On
$I^p\times B$ with a horizontal collar of $\partial I^p$ there
is a concordance to the horizontal atlas relative to a smaller
such collar. In both conclusions horizontality in a passive
direction is required on a returned smaller positive collar.
It need not hold in the intervening cutoff region.
\end{proposition}

Sections~\ref{stairs}--\ref{paths} prove the proposition without
using any of its following consequences. With all coordinates active
we write $T(p,q)$ for the sphere construction on a germ about zero,
choosing a sufficiently small cube first.

\begin{corollary}\label{cells}
For rank $q\ge2$, a lift in continuous parameters extends over cells of
dimension at most $q+2$. Two lifts of the same bundle on a finite
complex of dimension at most $q+1$ can be joined by a concordance.
Both rules hold in continuous parameters relative to a subcomplex on
which compatible data are given. On smooth manifolds one can finish
by smoothing, keeping closed subsets where the data are already
regular on an open neighbourhood.
\end{corollary}
\begin{proof}
Use a trivialization over each closed parameter disk.
A continuous parameter sphere can first be smoothed by Lemma~\ref{smooth},
using the concordance on an outer annulus. Apply $T(k-1,q)$ inside
for a $k$-cell. For comparison, if $A\subset Z$ is prescribed, fix
$\delta>0$ within the given product collars on $A$ and first set the
two end products on $Z\times([0,\delta]\cup[1-\delta,1])$. Now work
relative to their union with $A\times I$. Use the construction on
each remaining cell times $[\delta,1-\delta]$, relative to its
boundary, with $p=k$. A prism is identified
with a disk by rays from its centre. At this stage the identification
need only be continuous with continuous inverse.

Let $f\colon S^{k-1}\to X$ be the attaching map, possibly
noninjective, and let $\pi\colon D^k\to X\cup_f D^k$ be the
characteristic map. Write the disk frame as
$V(z)\colon\R^q\xrightarrow{\sim} E_{\pi(z)}$.
On the outer collar, for $|n|=1$ and $x\in E_{\pi(rn)}$, use
\[
 K_{\rm old}\big(f(n),V(n)V(rn)^{-1}x\big)
       =K_{\rm old}\big(f(n),V(n)y\big),\qquad x=V(rn)y .
\]
Thus the chart is independent of $r$ in disk coordinates.
In a bundle trivialization near $f(n)$ in the quotient, the
matrix of $V(n)V(rn)^{-1}$ is continuous and equals the identity
at $r=1$. The old chart and its collar preimage define an open
domain in the quotient. All representatives of an identified
point give the same values and the same vertical derivatives
in this trivialization. These descend continuously by the
quotient property, or by pasting on smaller closed patches.
The transitions on the collar are exactly the old ones. On its
inner side use closed pasting. The finite construction has a
common positive radius by compactness.
\end{proof}

For the applications below, the cells of $\CP^j$ use the unit vector
$(z,\sqrt{1-|z|^2})$ on the closed ball of $\C^j$.
This also gives a unit frame for the pulled-back line up to and
including the boundary. The quaternionic analogue works for $\HP^1$.
Products of these frames and fixed orthonormal coordinates suffice
for the direct sums. A bundle identified with such a sum uses the
same frames through the given identification.

\section{A staircase with horizontal walls}\label{stairs}

Throughout, let
\[
 h(t)=\begin{cases}\exp(-1/t)&t>0,\\0&t\le0,\end{cases}
 \quad \beta(t)=\frac{h(t)}{h(t)+h(1-t)},\quad
 b(t)=\beta(3t-1).
\]
Use $b$ or a rescaling whenever a positive time collar is needed.
In particular successive homotopies have open regions of agreement
as atlases in all variables, including time. For $p=0$ the assertion
is immediate. For $p>0$ the induction at a fixed active count $a$
will first treat cubes using sphere assertions only at smaller $a$.
The two-dimensional strip at $a=1$ is treated independently below.

\paragraph{From a cube to a sphere.}
Use stereographic coordinates $u$ about a pole and the opposite
coordinates $u/|u|^2$ off that pole. Collapse a neighbourhood of
the pole by
\[
                  u\longmapsto (1-t+t b(|u|))u ,
\]
using the identity outside the unit coordinate ball. The resulting
atlas is horizontal for $|u|<1/3$, thus strictly outside radius
three in the opposite coordinates. Apply the cube assertion on
$[-4,4]^p$ in those coordinates, by affine rescaling. Its outer
boundary has a horizontal collar of width at least $1/2$ before
rescaling. Shrink the output collar if necessary to lie within this
one. Extend horizontally outside the cube. Use these two
concordances on the annuli of radii $[2/3,1]$ and $[1/3,2/3]$,
time increasing inwards with the indicated end flattening.
Fill the core horizontally. Every use of these annuli means
pullback by the direction and the flattened time, so the two
seams are product seams.

\paragraph{Normal products and rounding.}
For a rectangular cell use $[-1,1]$ coordinates on each axis.
A face product of width $\omega$ means that within distance
$\omega$ of the face the atlas is the pullback of its face
restriction by setting the defining coordinates to their face
values. Impose this for all proper faces. At a corner the normal
projections commute. Suppose an atlas on each facet of an
$n$-cube has this property along subfaces, and their restrictions
agree on intersections. Choose $0<\delta\le1/8$ strictly less
than every available normalized width, for instance the minimum
of $1/8$ and half of those widths. Constants on vertices need
no width constraint. On the inner band where some $|z_i|>1-\delta$
project to the corresponding signed facet and pull back its
atlas. The two projections on an overlap give the common pullback
from the intersection by the product assumption. This defines
one atlas on the band with the stated open extensions.

Take $m=1+\lceil4n/\delta\rceil$, so
$n^{-1/(2m)}>1-\delta/4$. For
$r=(\sum_i z_i^{2m})^{1/(2m)}\ge1-\delta/3$ use the base pullback
of this band atlas along
\[
              z\longmapsto(1-\lambda(r))z+\lambda(r)z/r
\]
where $\lambda=0$ for $r\ge1-\delta/8$ and $\lambda=1$ for
$r\le1-\delta/4$, with a reversed rescaled step between.
Both $z$ and $z/r$ have the same signed maximal component
of modulus greater than $(1-\delta/3)(1-\delta/4)>1-\delta$.
The segment stays in that band. Within normalized distance
$\delta/16$ of any facet the original normal product is unchanged.
The region $r\le r_0=1-\delta/3$ is identified with a round disk
by $z\mapsto (r/r_0)z/|z|$. This is smooth away from zero,
and the inner rim has the same radial product from both sides.
At zero use the horizontal core, so no regularity of this change
of coordinates at the origin is needed. The output retains
normalized width $\delta/16$ on every outer facet. In original
units this is the corresponding side length times $\delta/32$.

When changing the boundary by a finite sequence of homotopies,
retain corner products throughout. Take the minimum collar width
for this entire sequence before applying the rounding map.

\begin{lemma}[Open product gluing]\label{openglue}
Consider a finite rectangular grid, also allowing a product with
one time interval. Use all its faces, in their original units.
Suppose the assigned face atlases restrict to one another and
are normal products along all their subfaces in some positive
widths. Then the top cells glue on open sets. In the maximum
norm, a common extension width along their faces is $\omega/2$,
where $\omega$ is at most every available width and strictly
smaller than half the shortest grid interval.
\end{lemma}
\begin{proof}
Use the given atlases on cell interiors. Within $\omega/2$ of
a closed face set its fixed coordinates to their specified
values and clamp the free coordinates to their closed intervals.
Pull back the face atlas. The clamp need not be differentiable
at an endpoint, but there the chart can be taken from the
normal product on the lower face, independent of this
coordinate on an open neighbourhood. Thus the resulting atlas
has the original regularity. At an overlap with a cell
interior this is exactly the required product in that cell.
If the neighbourhoods of two faces meet, their coordinate
intervals intersect in every coordinate, since distinct
disjoint intervals or vertices are separated by at least the
shortest grid interval. The point is within $\omega/2$ of the
intersection. In both prescriptions the extra fixed coordinates
of the intersection lie in product collars, so both give
the pullback of its one assigned atlas. This proves the fixed
transition rule also at corners. The same proof in product
coordinates applies to a rectangular face of a cubical sphere
times an interval, using its incident facets.
\end{proof}

\subsection{The subdivision}
Write $x=(x_{\rm p},x_{\rm a})$ and let $z$ be the first active
coordinate. Take $N=p+1$ equally spaced interior levels $y_d$,
$0\le d<N$, along the $z$ interval, with the same spacing $\Delta_z$
to the two ends. On the wall collar $|z-y_d|\le\Delta_z/4$ put
\[
 h_d(v)=\frac1L\sum_{m=0}^{L-1}
 \beta\big(4(NLv-Nm-d)-1/2\big),\qquad
 G_i(u,z)=h_d(u_i),\quad 1\le i\le p.
\]
Use a $\beta$ interpolation across each intervening gap and constant
continuation in $z$ past the outer collars. For any $v$ the two
neighbouring staircases differ by at most $1/L$ because their jumps
interlace. Consequently $\|D_xG\|\le C/L$ with
$C=2\sqrt p\max|\beta'|/\Delta_z$. Interpolate the base argument of
each input chart $K$ from $u$ to $G$ while leaving the fibre input
unchanged. The full vertical derivative factors as
\[
   D_xK\big(I+(D_x K)^{-1} D_uK\,tD_xG\big).
\]
The ratio $(D_x K)^{-1}D_uK$ is invariant under every fixed chart
change. On the compact box and base it is bounded. It suffices to
choose an integer $L>2C\sup\|(D_xK)^{-1}D_u K\|$, since the last
factor then has least singular value greater than $1/2$.
For example $h(t)+h(1-t)\ge e^{-2}$ and $0\le h'\le4e^{-2}$
on $[0,1]$, so $\max|\beta'|\le4$. Given a bound $M$ for the
displayed ratio use $L=1+\lceil16\sqrt p M/\Delta_z\rceil$.
Any rational upper bound inside this ceiling suffices.
All the staircases are constant at the corresponding ends on small
collars, so a horizontal base boundary collar persists throughout.
The same is true of the passive collars.

Subdivide each base axis into $2NL$ equal intervals of length
$\Delta$. Each interval meets the variation of at most one $h_d$.
Indeed a jump has support in scaled coordinates
$NLv\in[Nm+d+1/8,Nm+d+3/8]$. All staircases are constant in a
$\Delta/8$-neighbourhood of every division point, with open margins.
On a $k$-cell at least $N-k$ wall indices thus have all the $G_i$
locally constant throughout that cell and the corresponding wall
collar. Keep all such indices, so the set kept on a face contains
the set kept on the cell. The new atlas is horizontal near those
walls. It is also a product in the normal variables near each grid
face, even between walls. Near vertices $G$ can still depend on $z$,
but is independent of every base coordinate. Hence the chart there
is a fixed local diffeomorphism of the fibre and the atlas is
horizontal for every $x$.

\subsection{Two compressions}
In each cell we want a concordance from this atlas to the horizontal
one. In the ordinary induction the sides of the prism carry
lower-dimensional concordances. Use the deformed input at the
bottom and the horizontal atlas at the top. On the boundary of
each prism take $d$ to be the minimum of $\Delta_z/8$ and the
positive horizontal half-widths inherited for the designated
walls. Similarly take $d_{\rm p}$ to be the minimum inherited
passive half-width, capped at one quarter of each passive interval
length, when there are passive coordinates. Take all face product
widths from the actual earlier prisms and the grid, normalized
before rounding as above.
Use a smooth cutoff $\psi(x_{\rm p})$ equal to zero near passive
ends and one except strictly inside the given horizontal passive
collars. Take products of one-dimensional cutoffs, or $\psi=1$
when the passive list is empty. For instance take the steps from
$d_{\rm p}/4$ to $d_{\rm p}/2$ measured from each end.
The narrower open region where
$\psi=0$ remains horizontal. If $\psi$ is varying, a time-dependent
compression may give a nonhorizontal atlas there.

If a common wall $y_c$ of the boundary need no longer be preserved
inside, set
\[
 \phi_c(t,x)_z=z+t\psi(x_{\rm p})(1-\eta)(y_c-z)
 \qquad (0<\eta<1).
\]
Here and for the second compression all other coordinates are
unchanged. Choose $\eta$ times the whole $z$ length less than half
the common wall collar width, for instance $\eta=d/(4l_z)$ with
$l_z$ the full interval length. The vertical determinant is at least
$\eta$. On the rounded boundary use the pullback by $\phi_c$ in
a radial homotopy. This means the base and fibre map
$(\rho,\theta,x)\mapsto(\theta,\phi_c(b(2-2\rho),x))$
on the round annulus $1/2\le\rho\le1$. At $t=1$ one is either in a horizontal wall
collar or in a passive collar. The resulting chart $\phi_c(1,x)$
is independent of the base and can be changed to $x$ on a time
plateau. Fill the rest horizontally.

When at least two walls must persist, let $y_-<y_+$ be the extreme
ones. Make a smooth strictly increasing function $\chi(z)$ equal to
$z$ on a neighbourhood of $[y_-,y_+]$ and taking the outer slabs
into the corresponding wall collars. For a common width $d$, integrate
outwards from each extreme wall with speed one at first, dropping
smoothly to a positive constant $c<1$ by distance $d/4$ and staying
there. Require $c$ times the full interval length to be less than
$d/4$. For example take $c=d/(8l_z)$ and speed
$1-(1-c)\beta(8u/d-1)$ at outward distance $u$.
Use the same radial convention with the following compression.
\[
 \alpha(t,x)_z=(1-t\psi)z+t\psi\chi(z).
\]
The determinant is at least $c$. This compression is the identity on
open collars of all the designated walls, for every $t$. At $t=1$
both outer slabs are horizontal in the pulled-back structure. Use
horizontal fillings there. On each intermediate box, between consecutive
designated walls, $z$ is now passive. Its boundary sphere data can
be filled with one fewer active coordinate. The narrower horizontal
collars ensure agreement on open neighbourhoods of the common walls.
In these recursive calls use input passive width the minimum of
$d/16$ and $d_{\rm p}/8$, omitting the latter for an empty old list.
Retain the minimum of this width and the widths returned by all
adjacent calls. This records both the surviving wall collars and
the old passive collars. In a one-wall top filling only the old
passive ends need to be retained, again at width $d_{\rm p}/8$
when applicable. These smaller widths keep the closed collars
strictly inside the regions of constancy.
All substitutions are defined a little beyond each closed box by
compactness and the strict margins in the construction.

\paragraph{Induction.}
Give vertices horizontal products and keep the exterior boundary
horizontal. Work in increasing cell dimension. For $1\le k<p$,
there are at least two walls to preserve, and $k\le a$.
When $a\ge2$ the intermediate calls are instances of
Proposition~\ref{fill} with parameters $(p',a')=(k,a-1)$.
Only one wall is needed on a top cell, with no internal wall
condition. Rounding retains a normal product of width at least
the original side length times $\delta/32$ at each face of the
prism. Two extensions near a common face are pullbacks of the
same earlier atlas by the same normal projection on either side.
At intersections of several faces the projections commute.
The time collars give the same rule at the two ends of each prism,
including the seam with the grid deformation. In a cube call use
the first half of time for the interpolation to $G$ with
parameter $b(2t)$. On the second half every cell uses the
same time coordinate $\tau=2t-1$. Its prism boundary carries
the already assigned side concordances at this very $\tau$,
without an individual change of their clocks. The rounding
parameters, including the clocks for radial annuli, operate
only inside this prism and leave all those normal products
unchanged. A recursive sphere filling inside the rounded prism
uses a new radial variable, with its outer restriction fixed.
Thus it does not reparametrize a side.

At each dimension normalize the already assigned widths of
the facets separately in every prism. Take the smallest
$\delta$ prescribed above at that dimension and use its $m$
for all those prisms. Record $\delta/32$ times the relevant
side lengths as the returned normal widths, and the passive
and wall widths prescribed after the two compressions.
At repeated uses take minima including all incident faces.
The exterior remains horizontal on a base collar of this
returned width by the normal product at every exterior face.
Intersect it with the original horizontal collar and the grid
collar of width $\Delta/8$ for the first half of time.
Apply Lemma~\ref{openglue}, capping $\omega$ also at a quarter
of the shortest side. Use time lengths in the same units when
joining the two halves. These rules give a positive width at
every step. Indeed a cube has $(4NL+1)^p$ cells of all
dimensions together, and each generates at most $N-1$
recursive sphere calls, all at strictly smaller $a$.
The sphere-to-cube reduction at a given $a$ calls just one
cube. New grid sizes and rounding exponents can be chosen
afresh inside each call.
If $(p,a)=(1,1)$ only the vertices and top cells occur.
This leaves $(p,a)=(2,1)$. In this case we construct the two
adjacent top cells first, leaving a narrow strip at their common
edge. Sections~\ref{squares} and~\ref{paths} fill the strip.

\section{An edge between two squares}\label{squares}

Assume $p=2$, $a=1$. Choose a wall on each square from its
designated set. Reserve strips of half-width $d=\Delta/100$ about
the edges. On each square use a base cutoff $\Lambda$, equal to one
except near vertices and the outer boundary, and equal to zero on
smaller neighbourhoods of them. For example take a product of factors
$1-\chi_i(u_1)\chi_j(u_2)$ over the vertices, with $\chi_i$ equal
to one within $2d$ of its grid point and zero from $3d$ onwards.
At outer edges multiply by cutoffs vanishing within $2d$ of the edge
and equal to one from $3d$ onwards. On the outer normal strips
the atlas is horizontal since its base argument lies on the outer
boundary. All changes of $\Lambda$ therefore occur strictly inside
horizontal patches. On an edge strip it is independent of the normal
coordinate, and the same from both sides. At crossings it is zero.

For all these folds use the same $d_{\rm sq}$, the minimum of
$\Delta_z/8$ and all the available horizontal half-widths at
the chosen walls on the squares. Use
$\eta=d_{\rm sq}/(4l_z)$ in $\phi_c$. This is independent of
the base strip width $d$. For passive directions take the minimum
$d_{\rm p}$ of their inherited half-widths, capped at a quarter
of each passive interval length. Use the same cutoff $\psi$
on all squares, with steps from $d_{\rm p}/4$ to $d_{\rm p}/2$
at each end. Without passive directions take $\psi=1$.

Outside the strips make the following fold in the concordance
parameter $\tau$ on a square with wall $y_c$:
\[
 A_c(u,\tau,x)=\phi_c\big(\Lambda(u)b(2\min(\tau,1-\tau)),x\big).
\]
In the first half pull the given atlas back by $A_c$.
In the second half use $A_c$ itself as a chart.
On an open band of the seam, the image is in a horizontal wall or
passive collar when $\Lambda=1$. Where $\Lambda<1$ the input is
already horizontal on a neighbourhood. Thus both prescriptions
agree as atlases on the seam, including the time variable.
The vertex patches and the outermost boundary strips can be given
the horizontal atlas. If the two adjacent walls are the same, use
the same fold across the intervening strip.

Otherwise parametrize the strip between vertex patches by $I_s\times I_u$,
with $u$ normal to the edge. The end cuts lie in the interior of
the plateau $\Lambda=0$. The input there is pulled back from a
single edge atlas $\mathcal E$ on $I_s$. We must fill the prism
\[
           I_s\times I_u\times I_\tau .
\]
Its bottom carries $\mathcal E$ for the entire $u$ interval,
its top is horizontal, the two long sides carry the two folds,
and the end faces are horizontal. Each face has product collars
at its edges. The following construction will stay horizontal near
the ends of the passive coordinates.

\subsection{Reduction to a compactly supported path}
Let $B_e$ be the subbox between the two distinct walls. All its
fibre boundary collars are horizontal for $\mathcal E$. Transport
from $0$ to $s$ therefore gives a diffeomorphism $U(s)$ of $B_e$.
Indeed local continuations are obtained by solving a constant level
equation with the inverse of a chart on a fibre. Uniqueness follows
from the fixed transitions. The horizontal collars prevent escape,
and a finite cover of the compact prism gives continuation for the
whole interval in either direction. A finite chain of these local
inverses near each trajectory proves joint $C^2$ regularity. This
avoids losing a derivative by passing to a vector field.
The path is the identity on the fibre boundary collars, starts at
the identity and is constant on the two base end collars. Extend
it by the identity outside $B_e$. Its level map is $U(s)^{-1}(x)$.
Denote the corresponding atlas on the whole box by $\mathcal U$.
We impose no condition that $U(1)$ be the identity.

We next deform the full prism boundary, keeping its corner products.
For $0\le\lambda\le1$ let $a=\lambda\Lambda(s)$. In the folds replace
$A_c$ by $\alpha(a,A_c)$ using the two edge walls. In the
definition of $\alpha$ in Section~\ref{stairs} use wall width
$d_{\rm sq}$ in place of $d$, which here measures a base strip.
On the bottom use the pullback of $\mathcal E$ by $\alpha(a,x)$,
and on the top use the chart $\alpha(a,x)$.
The end faces are unchanged. The seam argument persists because
$\alpha$ sends each horizontal collar of an extreme wall into
itself and preserves passive coordinates. Indeed $\chi$ is the
identity between those walls and its speed outside is at most
one, so its distance to the adjacent extreme wall does not
increase. The same holds for the convex combination defining
$\alpha$. The full fold need not land in the smaller region
where $\alpha$ is the identity.
On the sloping parts of the cutoff the top really depends on $s$.
In fact at $\lambda=1$ the last component has derivative
$\Lambda'(s)\psi(\chi(z)-z)$ there.

At $\lambda=1$ one may replace every occurrence of $\mathcal E$
by $\mathcal U$. For $\Lambda=1$, the outer compression sends the
fibre input either into $B_e$ or into a horizontal collar where
both atlases agree. For $\Lambda<1$, both atlases are locally
horizontal before substitution. Our cutoffs leave open margins in
these alternatives. The equality is between pulled-back atlases,
so it includes derivatives in all the face variables. Keep a time
plateau here, then reverse the compression with $\mathcal U$ in
place of $\mathcal E$. This removes the outer slabs without ever
requiring a global transport for the uncompressed atlas on them.

In these two deformations use the same deformation parameter
on all faces, including the upper face with chart $\alpha(a,x)$.
Near $\tau=0$ and $\tau=1$ the fold $A_c$ is $x$, so its two
modified side formulas are respectively the modified bottom
and top formulas, constant in the normal coordinate. On both
end collars in $s$, $\Lambda=0$ and the input is horizontal,
also throughout the substitution of $\mathcal U$. All side
restrictions there are compatible with $x$ on a common open
band. The switch at full compression uses equality on the
whole face including these bands. Thus the original corner
products persist with these clocks.

\subsection{The square associated to a path}
Cut $I_s\times\partial(I_u\times I_\tau)$ open at the middle of
the top. Let $t$ traverse the perimeter once, going down the first
side, across the bottom and up the other side. Normalized arclength
gives a square with coordinates $(s,t)$. Its atlas $B(U)$ is
specified by the following table, using the corresponding $\tau$
on each side.
\[
\begin{array}{ll}
 \text{top} & x\\
 \text{upper half of either side} & A_c\\
 \text{lower half of either side} & U(s)^{-1}(A_c)\\
 \text{bottom} & U(s)^{-1}(x)
\end{array}
\]
Extend the entries into adjacent plateaux to obtain open domains.
At the middle seam, where the full compression misses the support,
the two charts agree. On regions with $\Lambda<1$, the transition
there is a fixed $U(0)^{-1}$ or $U(1)^{-1}$. On the end collars
$\Lambda=0$ and $U$ is constant. Thus all four edges of the square
have horizontal collars.

\paragraph{Corners during the deformation.}
At the four old prism corners, a moving square need not stay a product
in the perimeter parameter. Before using any of the following
homotopies, fix a continuous piecewise smooth map from the perimeter
to its parameter circle. On each segment modify arclength only inside
the original product collars, making it constant near either end
with the correct corner value. Pull all the square homotopies back
by this same map. It makes no change to the original atlas, makes
every intermediate atlas a product at both sides of each corner,
and permits the rounding procedure of Section~\ref{stairs}. Keep
the cut and both $s$ ends horizontal. The remaining two prism faces
can then stay horizontal throughout.
For example on a segment of length $l$ with collar width
$w<l/4$, replace distance $v$ from an endpoint by
$v\beta(4v/w-1)$ on its half of the segment. This leaves a
constant interval of length $w/4$ at each corner. Use this
fixed perimeter map after all subsequent square homotopies
have been specified. Take the smallest available end and
passive widths for their finite list before choosing
$\delta,m$ for this prism, with the rules of
Section~\ref{stairs}. Thus no interpolation between different
roundings of the same boundary is needed.

\paragraph{Homotopies of paths.}
A joint $C^2$ path homotopy with fixed endpoints, common constant
end collars and support in a fixed compact subset of $\operatorname{int}B_e$
gives a concordance by the table. All these deformations of
the prism boundary take place on nested inner collars of the
rounded prism. The actual faces at the outer rim and the original
folds on the neighbouring squares retain their initial cutoffs
and compression constants. The full fold must miss the support
on its seam. To arrange this first take $\eta$ smaller, then take
$\psi=1$ on a larger region, keeping its change strictly in the
passive collars outside the support. Move the end changes of $\Lambda$
closer to the ends if necessary. Interpolate these choices while $U$
is unchanged. During the interpolation a point at the seam always
lies either where the old path is constant, where the fibre input is
in its identity region, or in a passive collar. This permits any
finite sequence of the stated path homotopies.

\paragraph{Concatenation.}
For a successive path piece $V(s)C$, with $C$ the final transport
of all preceding pieces, a lower chart is $C^{-1}V(s)^{-1}(A_c)$.
The left factor is a fixed postcomposition, hence removable on this
piece. On the constant band at a join change $\Lambda$ down to zero
on a smaller band. The two sides of the fold still use a fixed
transition across the middle, since the total transport there is
constant in both $s$ and the deformation parameter. This separates
the square into squares with horizontal collars. We can use the
same symmetric end cutoff on each rescaled piece, since all paths
in the finite word have common end collars.

For $V$ starting at the identity, the reverse traversal
$V^{\mathrm{rev}}(s)=V(1-s)V(1)^{-1}$ gives exactly the reflected
square as an atlas. Let $w_0,w_1>0$ be widths of constant end
collars of $V$ and put $w=\min(w_0,w_1,1/4)$. Choose a smooth
flattening $\sigma(s)$ equal to $s$ off the two collars of width
$w$, equal to $0$ near $0$, and satisfying
$\sigma(1-s)=1-\sigma(s)$. For example, on $[0,1/2]$ use
$\sigma(s)=s\beta(4s/w-1)$ and reflect. Then
$V(\sigma(s))=V(s)$ and $V(1-\sigma(s))=V(1-s)$.
The homotopy from $V(s)^{-1}$ to $V^{\mathrm{rev}}(s)$ is
\[
 V\big(\lambda(1-\sigma(s))\big)
 V\big(\sigma(s)+\lambda(1-\sigma(s))\big)^{-1},
 \qquad 0\le\lambda\le1 .
\]
It is constant on common end collars, with values $\id$ and
$V(1)^{-1}$, respectively.

\paragraph{Permuting and cancelling.}
A rectangle with horizontal boundary collars can be moved by positive
axis scalings and translations. Use the inverse moving placement as
base map and use $x$ outside. On the overlapping collars this is
horizontal even in the motion parameter. Shrink the rectangles in
their own strips to side lengths below one tenth of the least strip
width. Exchange two adjacent centres by moving them first to heights
$3/4,1/4$, then horizontally, then back to the middle. Smooth each
time parameter at its ends. There is room to avoid all other
rectangles. Expand into the new strips. Only the base is moved.

Place a square and its mirror side by side in equal widths.
Their union, scaled to the unit square, is the pullback by
$(s,t)\mapsto(1-|2s-1|,t)$. Smooth this tent function at its
peak and ends within the horizontal collars so that the initial
atlas is unchanged. If the result is $T(s)$, pull back by
$((1-\lambda)T(s),t)$. The outer boundary stays horizontal and
the final map gives the horizontal atlas. We conclude that every
successive word with equal positive and negative occurrences of
each path has a fillable prism boundary. The argument requires
a path homotopy with fixed endpoints, which we give next.

\section{A path factorization with joint derivative bounds}\label{paths}

We prove the factorization used in Section~\ref{squares}. This is
a disjoint-support commutator construction in the spirit of Mather
\cite{Mather}. The quantitative feature is to use subintervals of
a fixed straight isotopy. Write $fg=f\circ g$ and
$[f,g]=fgf^{-1}g^{-1}$.

\begin{lemma}\label{word}
Let $U(s)$ be a jointly $C^2$ path of diffeomorphisms of a box in
dimension $q\ge2$, starting at the identity, constant near both ends
of $I$ and equal to the identity off a compact subset of the open
box. Relative to the endpoints it is jointly $C^2$ homotopic to
a successive word of paths starting at the identity and their reverse
traversals, with equal multiplicities for each pair. The homotopy
has uniform end collars and a common compact support in the open box.
\end{lemma}

\begin{proof}
Affinely rescale the open box to $(-1,1)^q$. Use one conjugation by
a diffeomorphism $D$ taking the common support strictly inside
$B_0=(-1/6,1/6)^q$. Coordinatewise one can use
$t\mapsto\tanh(c\operatorname{arctanh}t)$ for small $c>0$.
All the factors below will be supported in $[-3/4,3/4]^q$, so the
conjugation back causes no boundary regularity problem. Denote the
conjugated path by $u$. Use a flattened $t=t(s)$ equal to $s$
except on the two constant end collars and mapping each collar
into itself, so $u(t(s))=u(s)$. Set
\[
 g_m(s)=u(mt/M)\,u((m-1)t/M)^{-1},\qquad 1\le m\le M.
\]
We have $g_M\cdots g_1=u$ exactly. Taking
$M>2\sup\|\partial_sD_x u\|\sup\|(D_xu)^{-1}\|$ gives
$\|D_x(g_m-\id)\|\le1/2$. This uses the difference of the spatial
derivatives at two times at distance at most $1/M$ evaluated at
the same inverse image. No smallness of second time derivatives
is required.

Fix a factor $g=\id+f$ and extend by the identity off the box.
For $0\le a\le1$ let
$\Phi_a(s,x)=(s,x+a f(s,x))$. This is a diffeomorphism by contraction
in the spatial variable. Put $N=2^q$. Label intervals by words in
$1,\ldots,N$, starting with $[0,1]$ for the empty word.
If $w$ has interval $[a,b]$, assign to $jw$ its $j$th equal
subinterval from the left. Set
\[
 v_w=\Phi_b\Phi_a^{-1},\qquad
 v_w-\id=(b-a)(0,f)\circ\Phi_a^{-1},\qquad
 v_w=v_{Nw}\cdots v_{1w}.
\]
These preserve $s$ and are the identity off the original compact
support in $B_0$. Use the maximum of the sup norms of the function
and the first two full derivatives, with Euclidean operator norms.
For $H=\max(1,\|(0,f)\|_{C^2})$ and $L=3+2H$, the block inverse
derivative has norm at most $L$. Indeed its diagonal blocks are
$1$ and $B=(I+aD_xf)^{-1}$ with $\|B\|\le2$, and the lower left
block is $-aB\partial_s f$ of norm at most $2H$.
Twice differentiating $\Phi_a\Phi_a^{-1}=\id$ bounds the
second derivative of the inverse by $L\cdot H\cdot L^2$.
For $(0,f)\circ\Phi_a^{-1}$ the three bounds are $H$, $HL$
and $HL^2+H^2L^3$. Thus
\begin{equation}\label{interval}
 \|v_w^{\pm1}-\id\|_{C^2(s,x)}
       \le JN^{-|w|},\qquad J=H(1+L+L^2+L^3H).
\end{equation}
For the inverse simply exchange the interval endpoints.

\paragraph{Placing the copies.}
Let $Q=[-1/2,1/2]^q$ and enumerate sign vectors
$\epsilon_j\in\{-1,1\}^q$. Set $a_j=\epsilon_j/2$ and
$A_jx=x/3+\epsilon_j/3$. An isotopy realizing this affine map on
$Q$ at time one is
\[
 \chi(x)=\prod_i(1-\beta(8|x_i|-5)),\quad
 h=1-\tfrac23 t\chi(x),\qquad
 \Psi_j(t,x)=a_j+h(x-a_j).
\]
It is supported in $[-3/4,3/4]^q$. Since
$(x_i-a_{j,i})\partial_i\chi\le0$, we have
\[
 \det D_x\Psi_j=h^{q-1}\big(h+(x-a_j)\cdot\nabla h\big)\ge 3^{-q}.
\]
Rays from $a_j$ are preserved and radial length is strictly
increasing from zero to infinity. Inversion for output length $l$
uses bisection on $[l,3l]$. Write $\psi_j=\Psi_j(1)$.

Use $A_{jw}=A_j A_w$ and $A_\varnothing=\id$. The boxes $A_wB_0$
are pairwise disjoint. Indeed the corner cubes $A_j Q$ are
disjoint and miss $B_0$, and common prefixes can be cancelled.
On the box $A_wB_0$ define
\[
 P_j=A_w v_{jw}A_w^{-1},\qquad P=A_w v_w A_w^{-1}.
\]
Outside all the boxes take the identity. In these formulas affine
maps act only on $x$. At depth $k$ a displacement is scaled by
$3^{-k}$ and its full input derivative by at most $3^k$ per order.
From \eqref{interval} the error of keeping depths $0,\ldots,K$ is
therefore at most
\begin{equation}\label{tail}
             J(3/N)^{K+1}
\end{equation}
in joint $C^2$, also for the inverse. The bound uses a supremum,
since interiors of the boxes never overlap. Finite truncations are
$C^2$ by the support condition. The estimate proves convergence of
all derivatives through order two even at accumulating boxes. Each
limit is a diffeomorphism, since on each box the inverse is given
by the inverse prescription, and off the boxes it is the identity.

\paragraph{The word.}
The subinterval products give $P_N\cdots P_1=P$. Conjugating $P_j$
by $\psi_j$ puts its copies exactly in the branch $jw$, with maps
$v_{jw}$ in those coordinates. Consequently, writing
$Q_j=\psi_jP_j\psi_j^{-1}$, we have $Q_N\cdots Q_1=P g^{-1}$
because only the root is missing. The root commutes with the rest.
It follows that
\begin{equation}\label{comm}
 \begin{split}
 g&=P_N\cdots P_1 Q_1^{-1}\cdots Q_N^{-1}\\
  &=\prod_{j=1}^N C_j[P_j,\psi_j]C_j^{-1},
 \qquad C_j=P_N\cdots P_{j+1}.
 \end{split}
\end{equation}
Here $j=1$ is leftmost. The second equality follows by cancelling
successive conjugators. If all $P_j$ are truncated at depth $K$,
the first line has value $g$ on the root, the identity at depths
$1$ through $K$, and the copies of $v_w^{-1}$ at depth $K+1$.
The bound \eqref{tail} thus also applies to the whole first line.
We use the exact limits in the atlas.

In both occurrences of each $\psi_j$ in \eqref{comm}, substitute
$\Psi_j(1-\lambda+\lambda t(s))$. At the starting end $P_j$ is
the identity. At the final end the substituted map is $\psi_j$.
Thus both end collars of the word are fixed. At $\lambda=1$ absorb
the conjugations using
$C[A,B]C^{-1}=[CAC^{-1},CBC^{-1}]$. Both paths in each
commutator now start at the identity. Perform this for every
fragment and conjugate back by $D^{-1}$.

Finally write the pointwise product as $W_m(s)\cdots W_1(s)$,
counting each path or inverse as a single letter. Change the
argument of letter $j$ linearly from $s$ to $b(ms-j+1)$.
Only finitely many positive end collars must be intersected.
This gives a successive word, with previous endpoints on the right.
Replace pointwise inverses by the reverse traversals using the
homotopy in Section~\ref{squares}. The symmetry of $b$ ensures
the two time schedules are reflections. All homotopies have support
in the inverse image under $D$ of the indicated closed cube and have
common end collars. This proves the lemma.
\end{proof}

\begin{proof}[Conclusion of Proposition~\ref{fill}]
Apply Lemma~\ref{word} to the compactly supported path obtained from
each two-wall strip. Section~\ref{squares} makes its boundary atlas
horizontal by a sequence of concordances with the required corner
products. Use these on nested collars as in Section~\ref{stairs},
and fill the remaining prism horizontally. The passive collars can
be chosen uniformly by taking finite minima. This proves the last
case of the induction and hence both forms of the proposition.
\end{proof}

\section{Two opposite flags on complex projective space}\label{flags}

Write $C_j=\CP^j\subset C_4$, using the first $j+1$ coordinates,
and $o=[1:0:\cdots:0]$. Our aim is the following special lift.

\begin{proposition}\label{two}
The oriented rank-five bundle
$E=L_{\R}\oplus L_{\R}\oplus\eps^1$ on $C_4$ admits a lift
by the preceding operations and the formulas below.
\end{proposition}

\subsection{The one-line input}
Here is a fibrewise version of the projective construction
\cite[Theorem 2.1]{K5} for $\eps^3\oplus L_{\R}$.
Use local unit representatives $u_a$ of the line and write
$x_j=|(u_a)_j|^2$. Fix $\delta=1/10$.
At a patch centre retain the indices $I_a$ for which
$x_j\ge3\delta/4$. Shrink so that $x_j>\delta/2$ on the retained
set and $x_j<7\delta/8$ on the others. For each retained index use
a local real argument $t_{aj}$ with
$(u_a)_j=|(u_a)_j|\exp(2\pi i t_{aj})$.
For $Y_0=1-\sum_{j=1}^4Y_j$ put
\[
  f_j(Y)=h(Y_j-\delta)\bigg/\sum_{m=0}^4 h(Y_m-\delta).
\]
Since $\sum Y_j=1$, the denominator is positive.
For fibre coordinates $(U,V_a u_a)$ set
\[
\begin{split}
 X&=(x_1,x_2,x_3)+U,\qquad
 Z_0=\overline{(u_a)_4}+V_a,\qquad Y=(X,|Z_0|^2),\\
 K_a&=\left(X,Z_0\exp\left(2\pi i\sum_{j\in I_a}t_{aj}f_j(Y)\right)\right).
\end{split}
\]
On radius $\epsilon=\delta/64$ we have
$\max_j|Y_j-x_j|\le5\epsilon+\epsilon^2<\delta/8$, so omitted
weights vanish as germs. The vertical determinant is one by the
translation and the final radius-dependent rotation, also at $Z_0=0$.

If $u_b=e^{2\pi i c}u_a$, then $Z_{0,b}=e^{-2\pi i c}Z_{0,a}$.
On common active indices $n_{ba,j}=t_{bj}-t_{aj}-c$ is locally
a fixed integer. The chart change is
\[
 (X,Z)\longmapsto
 \left(X,Z\exp\left(2\pi i\sum_{j\in I_a\cap I_b}
            n_{ba,j}f_j(X,|Z|^2)\right)\right).
\]
Changing the branch of $c$ adds a common integer to the phase in
turns. Inverses and the triple law follow from the same formula.
Denote the resulting lift by $\mathcal P$.

\subsection{Three pieces with two connecting cylinders}
Let $W$ have centre $C_2\times C_2$ and two separate wings
$\{o\}\times C_4$ and $C_4\times\{o\}$. Join the centre to these
wings by cylinders on $\{o\}\times C_2$ and $C_2\times\{o\}$
respectively, from parameter zero in the centre to one in the
corresponding wing. The map to $C_4\times C_4$ forgets the cylinder
parameters. Let $E_W$ be the sum of the two indicated realified
lines and a trivial real line.

On $C_2$ the tautological real plane has a lift by
Corollary~\ref{cells} with $q=2$, using $p=1,3$.
Use the product of two such lifts and a horizontal real direction
on the centre. On each wing trivialize the line at $o$ by $e_0$
and use $\mathcal P$. On $\{o\}\times C_4$ identify
$(a e_0,b,s)$ with $((\operatorname{Re}a,\operatorname{Im}a,s),b)$.
On $C_4\times\{o\}$ identify $(a,b e_0,s)$ with
$((\operatorname{Re}b,\operatorname{Im}b,s),a)$.
The end lifts on each cylinder can be compared
by Corollary~\ref{cells}, since its end base has real dimension four.
This gives a continuous parameter lift $\mathcal F_W$ of $E_W$.

\subsection{A map with two punctures}
In coordinates $[z_0:z_1:z_2:z_3:z_4]$, remove $p_+=[e_1]$ and
$p_-=[e_3]$. Put
\[
 t_+=\frac{|z_0|^2}{\|z\|^2-|z_1|^2},\qquad
 t_-=\frac{|z_4|^2}{\|z\|^2-|z_3|^2},\qquad
 \kappa_i=1-\beta\left(10|z_i|^2/\|z\|^2-8\right).
\]
If both parameters are at least $1/2$, the two inequalities
force $z_1=z_2=z_3=0$ and $|z_0|=|z_4|$. Both parameters
are then $1/2$ and all three prescriptions agree. We specify two
vectors $X,Y$, padded with zeros, whose lines determine the
map to $W$. Their homogeneous dependence will also give the bundle
map. If both parameters are at most $1/2$, use the centre and put
\[
       X=(z_0,z_1,\kappa_1 z_2),\qquad
       Y=(z_4,z_3,\kappa_3 z_2).
\]
For $t=t_+\ge1/2$ put $c=1-\beta(8t-4)$,
$d=\beta(8t-6)$ and use the following prescriptions.
\begin{center}
\small
\begin{tabular}{llll}
\hline
Range of $t$ & Piece & $X$ & $Y$\\
\hline
$[1/2,5/8]$ & centre & $(z_0,c z_1,c\kappa_1z_2)$ & $(z_4,z_3,z_2)$\\
$[5/8,3/4]$ & first cylinder & $(z_0)$ & $(z_4,z_3,z_2)$\\
$[3/4,1]$ & first wing & $(z_0)$ & $(z_4,z_3,z_2,d z_1,d\kappa_1 z_0)$\\
\hline
\end{tabular}
\end{center}
The cylinder parameter is $8t-5$. For $t_-\ge1/2$ first reverse
the coordinates, apply the same table, then exchange $X,Y$ and use
the second cylinder and wing.

To check agreement, when $t_+\ge1/2$ we have
$|z_3|^2\le |z_0|^2$ and hence $\kappa_3=1$.
Likewise $t_-\ge1/2$ implies $\kappa_1=1$.
In the centre $X=0$ would imply
$z_0=z_1=z_2=0$, giving $p_-$ or $t_-=1$. The argument for $Y$
is symmetric. In the table $z_0\ne0$, and the first three
coordinates of $Y$ can vanish together only at $t_+=1$.
There either $z_1\ne0$ or $\kappa_1 z_0=z_0\ne0$.
This proves continuity and nonvanishing throughout.
Using a unit representative $z$, the fibre isometry is
\[
       (za,zb,s)\longmapsto (Xa/\|X\|,Yb/\|Y\|,s).
\]
Scaling $z$ by a unit complex number scales both $X,Y$ by the
same number, with the opposite change of $a,b$. Pull back
$\mathcal F_W$ by these formulas to obtain a lift $\mathcal F$
off the two punctures.

\subsection{The comparison in dimension six}\label{compare}
Near $p_+$ use the holomorphic coordinates
\[
 (u,v)=\big(z_0/z_1,(z_4,z_3,z_2)/z_1\big)\in\C\times\C^3.
\]
Use the reversed order at $p_-$. Choose the unit representative
with positive dividing coordinate. On a sphere $|(u,v)|=r<1/4$
at $p_+$ we have $\kappa_1=0$ and $t_-<1/2$. Up to a common
positive factor the two vectors are
\[
             (u,c,0,0,0),\qquad (v_1,v_2,v_3,d,0),
 \qquad t=\frac{|u|^2}{|u|^2+\|v\|^2}.
\]
Here the functions $c,d$ above also apply for $t<1/2$.
At $p_-$ the two vectors are interchanged.
The image on the positive side lies in the six-dimensional space
\[
 A=(C_1\times C_2)\ \cup\ ((\{o\}\times C_2)\times I)
         \ \cup\ (\{o\}\times C_3)\ \subset W .
\]
On $A$ conjugate the first projective factor and exchange factors,
taking its cylinder to the opposite one without changing the
parameter. Over this map to $W$ the isometry of $E_W$ is
\[
                    J(a,b,s)=(b,\bar a,-s)
\]
for actual line vectors $a,b$. The two plane interchange has
positive determinant, while complex conjugation and the real
reflection each have negative determinant. Corollary~\ref{cells}
compares the restriction of $\mathcal F_W$ to the pullback by
this bundle map. The largest sphere call is $T(6,5)$.

Pull the comparison back to the positive sphere. The second end
is the negative sphere atlas at $R_0(u,v)=(\bar u,v)$ with constant
fibre isometry $J_0(a,b,s)=(b,\bar a,-s)$ in scalar coordinates.
This follows directly from the two normalized vectors.
A path in $\SO(5)$ removes $J_0$. Thus the two framed sphere
atlases are concordant after a reflection of the base. We now
realize their cancellation in one affine chart.

\section{Closing both holes in one cylinder}\label{cylinder}

Use the affine chart $z_1+z_3=1$ and its normalized representative
as the frame of both lines. Its real coordinates are
\[
  (x,t)=(z_0,z_4,z_2,\operatorname{Im}z_3,\operatorname{Re}z_3)
      \in\R^7\times\R .
\]
The two missing points are $0$ and $e=(0,1)$.
Fix $d=1/16$, put $R(x,t)=(x,-t)$, and for $n\in S^7$ write
$\mathcal F_+(n)=\mathcal F(dn)$,
$\mathcal F_-(n)=\mathcal F(e+dn)$, keeping all fibre coordinates
fixed in the affine frame.

\subsection{Frames and signs}
The maps from the two small spheres into the local coordinates of
Section~\ref{compare} respectively have formulas
\[
 \frac{(z_0,z_4,z_3,z_2)}{1-z_3},\qquad
 \frac{(z_4,z_0,-w,z_2)}{1+w},\qquad w=z_3-1
\]
where $w$ is used only at the second point. Deform each denominator
to one by shrinking the coefficient of $z_3$ or $w$ to zero.
The radii stay in $[d/(1+d),d/(1-d)]\subset(0,1/4)$.
The local unit representative is the affine unit representative
divided by the phase of the denominator. Multiply both complex fibre
coefficients by this phase during the deformation, ending at phase one.
This gives framed comparisons with the two coordinate spheres via
the linear isometries $L_+,L_-$ of the numerators. The resulting
base map $L_-^{-1}R_0L_+$ has determinant $-1$.

For explicit paths let $R_{a,b}(\theta)$ denote rotation in the oriented
orthonormal pair $a,b$, using indices for standard vectors, and put
\[
 P_s^{(n)}=R_{(e_1-e_3)/\sqrt2,(e_2-e_4)/\sqrt2}(\pi s)
                 \quad\text{on }\R^n .
\]
The path $P_s^{(5)}R_{2,5}(\pi s)$ joins the identity to $J_0$.
The path $P_s^{(8)}R_{2,7}(\pi s)R$ goes from $R$ to
$L_-^{-1}R_0L_+$. In the stated real coordinate order the latter
endpoint sends
\[
        (a,b,c,d',f,g,h,i)\longmapsto(c,d',a,-b,f,g,-h,-i).
\]
Using these paths in reverse at the appropriate ends, obtain a
concordance in a single frame
\[
        H(n,s)\colon \mathcal F_+(n)\ \leadsto\ \mathcal F_-(Rn).
\]

\subsection{Reducing the side to a path}
We change the lift inside
$D=\{(x,t): |x|\le d,\ -d\le t\le 1+d\}$.
Write $s=(t+d)/(1+2d)$ and $x=d\rho\omega$ with
$\omega\in S^6$. Set
\[
  \theta(\rho)=\pi\beta(4\rho-1),\qquad
  m(\rho,\omega)=(\sin\theta(\rho)\,\omega,-\cos\theta(\rho)).
\]
This is independent of $\omega$ near zero and equals $e$ for
$\rho\ge1/2$. Define a map of the boundary of $D$ into the punctured
chart by
\[
 h_{\partial}(x,t)=
 \begin{cases}
  d\,m(\rho,\omega)&s=0,\\
  e+dR\,m(\rho,\omega)&s=1,\\
  (d+(1-2d)s)e&\rho=1.
 \end{cases}
\]
The values agree at corners. The straight homotopy from the inclusion
to $h_{\partial}$ misses both punctures. For $x\ne0$ the first seven coordinates
are a positive multiple of $x$ before the last instant. The cap
centres are fixed and the final two spheres and joining segment avoid
both points. Pull back $\mathcal F$ by this homotopy with the affine
fibre coordinates held constant. Use it on the outer collar of $D$
given by homotheties about the centre with factors in $[3/4,1]$.
Only the image in the punctured chart is used to evaluate the old
lift. The homothety collar at a rim of this cylinder need only
be continuous in base parameters, as does the square-to-disk
identification used below. Both occur before the final
smoothing of Lemma~\ref{smooth}.

For a quantitative margin the distance to either puncture throughout
is at least $d/16$. On the side, up to time $3/4$ use the first
component of length at least $d/4$, and later use the last coordinate
in $[d/2,1-d/2]$. On the caps $\rho\le1/4$ preserves the last
coordinate. Otherwise use the first component of length at least
$d\rho/4$ up to time $3/4$, and subsequently the reverse triangle
bound $d(3-\sqrt2)/4$ for the distance from the nearer point.

\subsection{The remaining square}\label{remainingsquare}
In the inner cylinder use the same normalized parameters.
The required side path is
$P_0(s)=\mathcal F((d+(1-2d)s)e)$.
Give the boundary of the square with coordinates $(s,l)$ the atlases
$H(e,s)$ at $l=0$ and $P_0(s)$ at $l=1$, and the horizontal
atlas at $s=0,1$. At each corner these are compatible in the one
common fibre. They glue in continuous parameters. Fill by $T(1,5)$
after the smoothing concordance of Lemma~\ref{smooth}, and call the
result $J_{\rm sq}(s,l)$. On the inner cylinder use
\[
 \begin{cases}
     H(m(\rho,\omega),s)&0\le\rho\le1/2,\\
     J_{\rm sq}(s,2\rho-1)&1/2\le\rho\le1.
 \end{cases}
\]
The middle restriction is $H(e,s)$ on both sides. On the outer
part of each cap the required atlas is horizontal, as it is pulled
back from a point. The side has the required path. Closed pasting
and global smoothing on $E$ now prove Proposition~\ref{two}.
In particular we did not need a prescribed holonomy along the
joining segment. Its compatibility is supplied by the square.

\section{The Hopf boundary and the second circle action}\label{cones}

Recall the step $b(t)=\beta(3t-1)$ of Section~\ref{stairs}.
It is zero for $t\le1/3$ and one for $t\ge2/3$. In particular
$b(3-4r)=0$ for $r\ge2/3$.

\subsection{The first cone}
\begin{proof}[Proof of Theorem~\ref{relative}]
Write $w=(w_1,w_2)\in S^7\subset\HH^2$. Use complex coefficients
on the \emph{right} in $w_j=a_j+\jj b_j$, and let $Z(w)$ be the
column of the four coefficients. For a complex unit $\lambda$,
$Z(w\lambda)=Z(w)\lambda$. Write the quaternionic fibre coordinate
with coefficients on the \emph{left} as $v=A+B\jj$.
The right circle quotient gives
\[
 h_{\rm R}\colon C_3\longrightarrow\HP^1,\quad
 [Z(w)]\longmapsto[w]_{\HH},\qquad
 (wv,z)\longmapsto\big((Z(w),0)A,(Z(w),0)B,z\big).
\]
The fibre formula identifies $h_{\rm R}^*\xi$ isometrically with
$E|_{C_3}$. Indeed $w\mapsto w\lambda$ requires
$v\mapsto\bar\lambda v$ and hence multiplies both $A,B$ by
$\bar\lambda$. Compare $h_{\rm R}^*\A$ with the restriction of
Proposition~\ref{two} by Corollary~\ref{cells} on the six-dimensional
$C_3$. Smooth relative to its end collars. Pull this concordance back
to $S^7$ keeping $(A,B,z)$ as the coordinates. It starts with the
actual charts $G_i(w,v,z)$.

For the next part put $c_\tau=(\cos(\pi\tau/2)Z(w),\sin(\pi\tau/2))$.
Pull the lift of $E$ back by
\[
      (w,v,z,\tau)\longmapsto
      \big([c_\tau],c_\tau A,c_\tau B,z\big).
\]
At $\tau=0$ this is the end of the preceding comparison.
At $\tau=1$ all dependence on $w$ has gone, so the horizontal chart
$(v,z)$ is admissible on a time plateau.
Use the first concordance with argument $b(3-4r)$ for
$1/2\le r\le3/4$, and the second with argument $b(2-4r)$ for
$1/4\le r\le1/2$. Keep the horizontal core inside and the original
charts outside. Thus all overlaps have positive collars and the
origin is regular. This proves the extension on an inner working
radius. The radius refinement below applies to this disk before
or after the second cone is constructed.
\end{proof}

Call this atlas $K_2(w,r,y)$, with $y=(v,z)$.
\paragraph{Geometric interpretation.}
The characteristic disk of the top cell of $\HP^2$ can be parametrized
by the unit vector $(rw,\sqrt{1-r^2})$. Its boundary frame is the
one just used. The continuous parameter gluing of Section~\ref{transfer}
applies to this disk. The relative assertion itself is on the smooth
parameter disk and needs no final change on its outer collar.

\paragraph{The specified seventeen charts.}
For clarity, let $F_i$, $0\le i\le16$, be the normalized chain in
\cite{K4}, giving the product at the first end and left multiplication
by the inverse group argument at the last. For $w_1w_2\ne0$ put
\[
      \widehat w_j=w_j/|w_j|,\qquad u=\widehat w_2\overline{\widehat w_1},\qquad
      s=\beta(3|w_2|^2-1),\qquad
      G_i(w,v,z)=\big(F_i(\bar u,s,\widehat w_1 v),z\big).
\]
The chain argument is $p=\bar u=\widehat w_1\overline{\widehat w_2}$
as in Appendix~\ref{seed}. Use the actual domains of the
chain, pulled back by this substitution. With equal block lengths
the respective time intervals are
$((3i-2)/48,(3i+2)/48)\cap I$.
On the cap at $w_2=0$ continue $G_0=(\widehat w_1v,z)$ and on the cap at
$w_1=0$ continue $G_{16}=(\widehat w_2v,z)$. Indeed
$u\widehat w_1=\widehat w_2$. The arguments $u,s,\widehat w_1v,z$
and hence the charts are invariant under
$(w,v,z)\mapsto(wq,\bar q v,z)$ for $q\in\Sp(1)$.
Thus these are pulled back from a lift of $\xi$ and the chart changes
are the original ones with the identity on the last coordinate.
The preceding proof leaves them unchanged on the outer quarter.
For the main theorem alone one may take any lift of $\xi$, obtained
directly by Corollary~\ref{cells} on $\HP^1$.

\subsection{The row map}
For $p\in\Sp(1)$ put $\iota(p)=\diag(L_p,1)$, where $L_p$ is
left multiplication on $\HH$. Let $B=G/\iota(\Sp(1))$. For $g\in G$
put
\[
 r_j(g)=g_{j1}-g_{j2}\ii-g_{j3}\jj-g_{j4}\kk,\qquad
 f(g)=\frac{(r_1(g),r_2(g))}{\sqrt{2-g_{15}^2-g_{25}^2}}\in S^7.
\]
The denominator is at least one. Since the first four entries in
row $j$ act by $v\mapsto\operatorname{Re}(r_j(g)v)$, one has
$f(g\iota(p))=f(g)p$. Consequently the formulas
\[
       \bar h([g])=[f(g)]_{\HH},\qquad
       A([g])=\psi(f(g))g^{-1}
\]
give a map $B\to\HP^1$ and a frame of $\bar h^*\xi$.
Let $R_\theta$ rotate the third and fourth rows by left multiplication,
with complex coordinate $y_3+i y_4$ of weight one. Then
\[
      f(R_\theta g)=f(g),\qquad A([R_\theta g])=A([g])R_\theta^{-1}.
\]

\paragraph{Explicit spin coordinates.}
Represent $(q,t)\in\HH\oplus\R$ by the quaternionic Hermitian matrix
\[
 X(q,t)=\begin{pmatrix}t&q\\\bar q&-t\end{pmatrix}.
\]
It squares to $(|q|^2+t^2)I$. Conjugation by $\Sp(2)$ preserves the
space of these matrices and its norm. The group is connected, as is
seen by taking the second column on $S^7$ with fibre $\Sp(1)$ and
using local orthonormal completion. Hence the image lies in $G$.
For any unit $a$, the matrix $X(a)$ belongs to $\Sp(2)$ and
conjugation by it acts by $v\mapsto2\langle a,v\rangle a-v$, by
polarization. Products of pairs give all products of two hyperplane
reflections, hence all of $G$. For an explicit local choice, align
columns $k=1,\ldots,4$ in that order. For the current column $u$,
choose $w=\pm e_{k+1}$ with $\langle u,w\rangle<1/2$. Reflections
with normals $u-w$ and then $w-e_k$ take $u$ to $w$ to $e_k$
without disturbing previously aligned columns. Both normals have
length greater than one. The pair lifts to
$X((w-e_k)/|w-e_k|)X((u-w)/|u-w|)$. The last column is forced
by orientation. Invert the accumulated product to obtain a lift
of $g$. Either admissible choice gives the same column up to sign.
The kernel commutes with the diagonal matrix $X(0,1)$ and then
with all $X(q,0)$, forcing it to be $\{\pm I\}$.
The differential has zero kernel by the same commutation calculation.
The tangent space of $\Sp(2)$ consists of skew-Hermitian matrices
and has real dimension ten. Thus lifts are smooth locally.

The subgroup $\diag(p,1)$ maps to $\iota(p)$.
The second column of a lift therefore identifies $B$ with
$S^7/\{\pm1\}$. This time use \emph{left} complex coefficients
$q=a+b\jj$ in the column, denoted by $z\in S^7\subset\C^4$.
Conjugation of $X(q,t)$ by $\diag(\lambda,\lambda)$ for
$\lambda=\exp(i\theta/2)$ sends $q$ to $a+\lambda^2 b\jj$,
exactly the rotation $R_\theta$. A lift of $R_\theta g$ is
obtained by left multiplication of a lift of $g$ by
$\diag(\lambda,\lambda)$, sending its second column to
$\lambda z$. The effective circle
acts freely on $B$, and its quotient is $\pi\colon B\to C_3$.
We have $\bar h=h_0\pi$ for a smooth map $h_0\colon C_3\to\HP^1$.
This quotient uses the row rotation. No identification of $h_0$
with the right Hopf map $h_{\rm R}$ is made.

\subsection{The second cone}
Set
\[
 \begin{split}
 d_0(z)&=(z_0^2,z_1^2,z_2^2,z_3^2)\big/\sqrt{\textstyle\sum|z_j|^4},
 \qquad d([z])=[d_0(z):0]\in C_4,\\
 D_z(y)&=\big(y_1,y_2,-y_5,\overline{y_3+i y_4}\,(d_0(z),0)\big).
 \end{split}
\]
The denominator is at least $1/2$, and
$d_0(-z)=d_0(z)$, $d_0(\lambda z)=\lambda^2d_0(z)$.
Therefore $D_{\lambda z}(R_\theta y)=D_z(y)$. The two sign changes
from conjugation and $-y_5$ cancel. The formula
\[
    J_{[z]}\big(A([g])y\big)=D_z(y)
\]
defines an oriented isometry from $h_0^*\xi$ to
$d^*(\eps^3\oplus L_{\R})$ on $C_3$. The right subgroup and left
circle changes of representatives have both been accounted for.

Use Corollary~\ref{cells} to compare $h_0^*\A$ and
$J^*d^*\mathcal P$ over $C_3$, smoothing relative to the ends.
Pull the result back to $B$ in the frame $A$.
The starting charts are $G_i(f(g),g^{-1}y)$, and the final charts
are those of $\mathcal P$ at $(d([z]),D_z(y))$. Contract the latter
by pulling back along
\[
 \begin{split}
 c_\tau(z)&=\big(\cos(\pi\tau/2)d_0(z),\sin(\pi\tau/2)\big),\\
 (z,y,\tau)&\longmapsto
 \left([c_\tau(z)],\big(y_1,y_2,-y_5,\overline{y_3+i y_4}\,c_\tau(z)\big)\right).
 \end{split}
\]
Everything is invariant under $z\mapsto-z$.
At the final time there is no dependence on $z$, and the fibre map
is an isometry. With flattened times for the two pieces, denote this
concordance by $K_1([g],s,y)$, starting on the shared boundary and
ending horizontally.

\subsection{Retaining a prescribed fibre radius}\label{retain}
Suppose the input $\A$ is defined for $|y|<S$, and the constructed
concordances are available on a working radius $\rho>0$. They are
exactly the input on an open product collar of the common seam.
Choose $0<\lambda<\min(1,\rho/S)$. In the interior of each
concordance substitute $\lambda y$ for $y$. In the input collar
join this to $y$ by the scalar
$\lambda+(1-\lambda)b(t)$, in a rescaled time increasing towards
the common seam. Use the actual input atlas in the part of this
collar where the scalar varies. The scalar is identically one
on the part that must be retained. There is room for the change
even with the first disk collar prescribed, since $b(3-4r)=0$
already for $r\ge2/3$. For example, on that disk use the scalar
$\lambda+(1-\lambda)b(12r-8)$. On the inner side where it equals
$\lambda$ the two prescriptions agree on an open overlap.
At the horizontal ends constant scaling only changes a chart by
fixed postcomposition. The vertical determinant contributed by
a positive scalar $a(t)$ is $a(t)^5$. Its time derivative is
included in the pullback. This retains the full open input radius
$S$ on each cone, proving the disk assertion.

To pass from this ball to the entire fibre while keeping
$|y|\le R<S$, choose $R<R'<S$ and $0<b_0<\sqrt{S^2-(R')^2}$.
For $u=|y|$ put
\[
 \chi(u)=\beta\big((u-R)/(R'-R)\big),\qquad
 C(y)=\left(1-\chi(u)+\chi(u)\frac{S}{\sqrt{b_0^2+u^2}}\right)y .
\]
This smooth map is the identity for $u\le R$. In the transition
range the new radial length is an increasing interpolation of
$u$ and $v(u)=Su/\sqrt{b_0^2+u^2}$. Its derivative is
$1-\chi+\chi v'+\chi'(v-u)>0$, since $v>u$ there and $v'>0$.
Above $R'$ the radial length increases strictly to $S$.
Thus $C$ is an orthogonally equivariant diffeomorphism onto the
open $S$-ball. The target radius of this last map may be smaller
than the disk radius already obtained. For example, given the
extension on the open unit ball, restrict it to the open
$3/4$-ball and use
\[
        R=9/16,\qquad R'=5/8,\qquad S=3/4,\qquad b_0=1/4 .
\]
Then $C$ fixes an open neighbourhood of the closed half-unit
ball. The small parameter $\lambda$ remains an internal choice.

\subsection{Assembly on the full product}
\begin{proof}[Proof of Theorem~\ref{main}]
Choose the lift $\A$ as above. Write $h=g^{-1}$. On a common
positive fibre radius $\rho$ the required charts are
\[
 K(g,t,y)=
 \begin{cases}
 K_2(f(h),2t,y)&0\le t\le1/2,\\
 K_1([h],2t-1,h y)&1/2\le t\le1 .
 \end{cases}
\]
This notation means every chart on its open preimage.
On a neighbourhood of the seam both sets of charts can be taken
to be exactly $G_i(f(h),y)$, because $h^{-1}h y=y$. The two ends
have charts $y$ and $h y$. Every substitution is on smooth
parameter manifolds, including near the constant ends.

For the prescribed-radius version use Section~\ref{retain} and
substitute $C(y)$ throughout. Otherwise one can simply substitute
$R_\rho(y)=y(1+|y|^2/\rho^2)^{-1/2}$ throughout.
This is a diffeomorphism from $\R^5$ onto the open $\rho$-ball.
Writing $a=(1+|y|^2/\rho^2)^{-1/2}$, its transverse and radial
eigenvalues are $a$ and $a^3$, with determinant $a^7>0$.
Both radial maps commute with orthogonal transformations. The two
end maps may therefore be postcomposed by the corresponding fixed
inverse to give $y$ and $g^{-1}y$.
The corresponding level sets are the required connected graphs.
At every point vertical invertibility makes the vertical bundle a
complement to the leaf tangent bundle. The vertical basis gives the
claimed normal framing. The same complement is contained in every
time slice, proving transversality to the slices as well.
\end{proof}

\section{Choosing radii and evaluating the construction}\label{bounds}

We describe how to make the local choices in the proof. For a general
input the analytic data consist of chart formulas on open patches,
fixed transitions on specified overlaps, positive collar widths and
bounds or moduli for the derivatives used below. For an abstract $C^2$
input the compactness arguments still give the relative extension,
without a claim to extract numerical bounds from the assertion of
regularity alone. Throughout the flag map, the cylinder and the
cones we use the same convention as for the grid. Each closed
piece is evaluated with its own continuous formula and modulus
on a neighbourhood of that piece, using its chosen branch.
For example a nonzero denominator is kept away from zero by
shrinking there, and a collapsed angular variable is evaluated
with its constant formula near the collapse. One can clamp an
interval parameter to its defining interval for these estimates.
The neighbourhood extensions are only for bounding oscillation.
They need not agree away from the closed pieces.

\paragraph{Finite covers and inverse branches.}
Use finitely many compact coordinate patches with interiors covering
the base. Over each patch work in an orthonormal frame. Keep an
open margin for every use of a chart and mark on each overlap the
fixed transition on a smaller patch. In taking a preimage, record the
target patch and use its recorded transition. At a closed gluing
the postcomposition in Section~\ref{transfer} can be read off
on one fibre. For charts $K_i,K_j$ meeting over $b_0$ it is
$K_i(b_0,\cdot)\circ K_j(b_0,\cdot)^{-1}$ in a common frame,
using the specified inverse branch. For identical representatives
it is the identity.
To match a horizontal chart to a chart over a fixed base point
$b_0$, use $x\mapsto K_i(b_0,x)$ or its local inverse. For
instance, the corners of the square in Section~\ref{remainingsquare}
use $b_0=de$ and $b_0=(1-d)e$. Changes of representatives use
only the recorded transitions. The two resulting transitions
agree near the image of the common fibre. A ball in that image
is obtained from the inverse test below, on a fibre ball contained
in the two original domains with the recorded transitions.
This gives a margin for the new transition without a test of
equality of arbitrary functions. Noninjective attaching maps
use the literal collar preimages instead.

For a chart $K(b,x)$ at a centre $(b_*,x_*)$ put
$A=D_xK(b_*,x_*)$. On sufficiently small closed patches, require
\[
  \|I-A^{-1}D_xK\|<1/2,\qquad
  |A^{-1}(K(b,x_*)-z)|<r/2
\]
on the ball of radius $r$ in $x$ for the intended target values $z$.
Then $x\mapsto x-A^{-1}(K(b,x)-z)$ is a contraction into that
ball, specifying the local inverse including its branch. For
transport over an edge, take short time intervals and spatial
patches with these inequalities for the starting levels. The
identity on the boundary collars keeps successive images in the
box. A finite cover of the base interval times the closed box by
smaller patches gives a uniform allowable step. Changes of inverse
patch in a chain give the same transported point by local uniqueness.
All choices use strict inequalities, so subdivision and enlargement
of norm bounds can be interleaved. At each finite stage keep the
smallest of the positive radii thus obtained.

For these tests one can work in the finite disjoint union of closed
parameter disks. A cover by the recorded open preimages is certified
on each disk by subdivision, including its boundary. No injectivity of
the quotient map on a boundary is required. In a collar use only
the preimages of old patches under the recorded attaching map, so
that the saturated domain has already been specified. Away from the
outer boundary one uses ordinary disk patches. For projective patches
one may try every retained subset $I_a$ and keep any one passing
the two strict inequalities in Section~\ref{flags}. In particular
equality with the threshold used to motivate the choice need never
be decided. The two signs in the reflection algorithm are handled by
the same open-cover rule.

Here is how to retain parameter moduli for the constructed
charts, in particular for the centre values and vertical
derivatives in Lemma~\ref{smooth}. Work on the compact
parameter disks before the attaching identifications.
Use the ordinary sum, product and composition estimates on
each smaller closed patch, and the inverse estimates below.
For a finite closed pasting of formulas that agree on their
common part after the prescribed postcompositions, certify
oscillation less than a given positive tolerance on each
small closed parameter box. Enclose the values from every
incident piece, dropping a piece only when the box is
certified disjoint from it. These tests terminate. Otherwise
a sequence of shrinking boxes with no such certificate would
have a subsequence converging to a point where all pieces
still present agree. Here the closed pieces and their
preimages are specified by finite closed conditions, so
strict exclusion is detected by refinement. The finite
formula enclosures shrink using the recorded moduli. For an
infinite placement first truncate to a uniform error less than
one eighth of the tolerance, using \eqref{tail}. Use
overlapping boxes, or test each box together with its
neighbours, to obtain a modulus. This calculation uses
parameter continuity on the disks and never assumes
differentiability across an attaching identification.

\paragraph{Margins in the flag construction.}
In the use of $\mathcal F$ on the complement of the cylinder and on
its boundary homotopy, unit representatives satisfy
$g_i=1-|z_i|^2\ge m_{\mathrm{flag}}=(d/64)^2$ for $i=1,3$.
Indeed a smaller value gives $|z_1+z_3|>1/2$ and an affine distance
less than $d/32$ to that puncture. This contradicts the
stronger $d/16$ separation established for the cap and side
homotopies in Section~\ref{cylinder}. The exterior itself
is at distance at least $d$ in the affine chart.
On the local sphere comparisons and denominator homotopies
the local radius $l$ lies in $[d/(1+d),d/(1-d)]$.
For the corresponding $g_i$ this gives $l^2/(1+l^2)$
and for the other at least $1/(1+l^2)$.
In the central regime $\|X\|^2\ge g_3/2$ unless $|z_1|^2>4/5$,
where that coordinate gives a direct bound. Exchange the indices
for $Y$. In the positive table $\|X\|^2\ge g_1/2$ and
$\|Y\|^2\ge g_1/8$ up to $t_+=7/8$. Afterwards $\|Y\|^2=1$
or $|z_1|^2>4/5$. Hence $m_{\mathrm{flag}}/8$ is a common lower bound for
the squared norms on the compact regions used. This avoids
evaluating the atlas arbitrarily close to a missing point.

\paragraph{Propagation of errors.}
On convex compact patches suppose $F,\widetilde F,G,\widetilde G$
have $C^2$ norms at most $M\ge1$ with approximation errors at most
$\delta$ and admissible image patches. Write $\omega$ for a uniform
modulus of continuity of $D^2F$. The chain rule gives
\[
 \|F\circ G-\widetilde F\circ\widetilde G\|_{C^2}
   \le (4M^2+2M)\delta+M^2\omega(\delta).
\]
Indeed the term $D^2F(G)[DG,DG]$ contributes at most
$M^2(\omega(\delta)+\delta)+2M^2\delta$, and $DF(G)D^2G$
at most $M(M+1)\delta+M\delta$.
For a limit with tail $\epsilon_K$ in \eqref{tail}, one may take
$\omega(r)\le2\epsilon_K+\omega_{D^2F_K}(r)$, first choosing
$K$ and then $r$. No third derivative of the limit is needed.

For $H=F^{-1}$ and an argument error $\eta$ in the value of the
inverse, if the two inverse derivative norms are at most $L$,
the first derivative error is at most $L^2(\delta+M\eta)$.
Indeed the direct derivatives evaluated at the two inverse
points differ by at most $\delta+M\eta$, and
$A^{-1}-B^{-1}=A^{-1}(B-A)B^{-1}$.
Substitute this into
$D^2H=-DH\,D^2F(H)[DH,DH]$ to get the second derivative error
bound
\[
             L^3(\delta+\omega(\eta))+3L^4M(\delta+M\eta).
\]
Here the first term changes the direct second derivative,
and each of the three inverse derivative factors contributes
at most $L^2M$ times its own error by telescoping.
For parameter-dependent inversion apply the same estimates with the
parameter adjoined as a preserved coordinate. After relative
smoothing use the fixed transitions in the equation for $z$ in
Lemma~\ref{smooth} to differentiate. In particular one never
differentiates a merely continuous base parameter in this step.

The chart data generated from the point by the formulas in this
paper can be evaluated using refinements with these margins, smooth
partitions from products of local cutoffs, and local inverses.
Take $\rho$ to be half the least radius from the final common
cover, including the input radius if prescribed. No useful numerical
value for this last $\rho$, or feasible bound on the number of grid
cells, is claimed. For the basic algorithm the chart values
can be computed to prescribed precision. Termination relies on
the compactness tests above and no complexity bound is proposed.
Equations \eqref{interval}--\eqref{tail} control
the infinite placements. A finite truncation by itself need not
satisfy the exact gluing equations.

\section{Higher regularity in rank five}\label{regularity}

\begin{proposition}\label{higher-regularity}
Write $r=k+\alpha$ with $k\ge2$ an integer and $0\le\alpha<1$,
interpreting $C^{k,0}$ as $C^k$. For $2\le r<3$ the construction
of Theorem~\ref{main} admits jointly $C^{2,\alpha}$ charts.
The relative assertion of Theorem~\ref{relative} holds at the same
regularity as its input in this range. Given in addition a
smooth lift of the real tautological plane on $\CP^2$, the
corresponding conclusions hold in class $C^{k,\alpha}$ for
all $2\le r<6$. Such a lift exists by the smooth argument
below using \cite[Proposition~2]{HRT}.
With that external result all the steps can also be performed
smoothly for smooth input. Appendix~\ref{newton} gives a
separate algorithm for the single smooth paths used here,
under its effective input assumptions. In particular,
Proposition~\ref{newword} in dimensions two and five also
gives the smooth conclusions for smooth input without using
the local right inverse of \cite{HRT}.
\end{proposition}

\begin{proof}
There are two dimensions to track. At the centre $C_2\times C_2$
of Section~\ref{flags}, construction of the plane atlas uses
$T(3,2)$. The intermediate two-cells can therefore require
Lemma~\ref{word} in dimension two. All other uses are in
dimension five. The passive variables are part of the box of
the compactly supported diffeomorphism. They count in the packing
even if only one active variable is left.

\paragraph{Finite regularity.}
For $q=2$ the placement of Section~\ref{paths} has contraction
$1/3$ and four copies. The estimate below would then require
$3^{1+\alpha}/4<1$ for $r=2+\alpha$. To cover the full range
$r<q+1$ in each dimension $q\ge2$, choose an integer $b\ge2$ and set
\[
  N=b^q,\qquad \rho=1/(8b),\qquad
  \theta=\rho^{1-r}/N=8^{r-1}b^{r-1-q}<1,
\]
increasing $b$ until the last inequality holds. In the cube
$[1/4,1/2]^q$ divide each side into $b$ equal parts and use
the $N$ subcube centres $c_j$. Put $a_j=c_j/(1-\rho)$ and
$A_jx=\rho x+c_j$. Each component of $a_j$ is at most $1/2$
since the largest component of $c_j$ is $1/2-1/(8b)$.
The closed cubes $A_j Q$ are disjoint, lie in $Q$ and miss $B_0$.
In the isotopy of Section~\ref{paths} use
$h=1-(1-\rho)t\chi(x)$ with these $a_j$. The same ray argument
gives determinant at least $\rho^q$, and the terminal map is
$A_j$ on $Q$.

The full maps $\Phi_a$ used in \eqref{interval} have inverses
of uniformly bounded $C^{k,\alpha}$ norm on the common compact
box. Indeed the first derivative inverse is bounded by the
block estimate there. Differentiating the inverse identity
successively expresses each derivative as a finite sum of
products of lower derivatives, the inverse first derivative and
derivatives of $\Phi_a$ at the inverse point. This gives bounds
by induction, including the last seminorm by the product estimate
and Lipschitz continuity of the inverse. The same calculation
applies after extension across the fixed collars. Hence
\[
       \|v_w^{\pm1}-\mathrm{id}\|_{C^{k,\alpha}}
                      \le C N^{-|w|}.
\]
It is the exact factor $b'-a'$ in the formula for a subinterval
$[a',b']$ that gives this estimate. No time derivative of order
$k+1$ occurs. Here $C$ is a uniform constant for this input
and regularity, with no numerical value required. Time is
unchanged in a box of depth $j$. For a mixed derivative of
order $k$ with $d$ spatial differentiations, the displacement
scales by $\rho^j$ and differentiation costs $\rho^{-jd}$.
The joint seminorm costs at most $\rho^{-j\alpha}$ since the
inverse placement keeping time fixed is $\rho^{-j}$-Lipschitz.
Thus the bound is at most
$C N^{-j}\rho^{j(1-d-\alpha)}\le C\theta^j$. At a fixed
depth the supports are disjoint. To compare points in two boxes
use the exit and entry points of their joining segment, where
all derivatives of the displacements vanish. This costs a factor
at most two. The norm of the entire displacement at that depth
is therefore bounded by $2C\theta^j$. The inverse satisfies the
same estimate. The tail from depth $J+1$ is at most
$2C\theta^{J+1}/(1-\theta)$. The word proof now applies unchanged.

At each regularity require all fixed transitions to be local
diffeomorphisms in that same class, using their restrictions to
a single fibre to compute them. On continuous parameter pieces use
continuous fibre derivatives up to $k$
with local uniform H\"older bounds of exponent $\alpha$ in the
fibre at the top order. Closed pasting preserves these bounds on
smaller patches by using one common transition on each piece.
Indeed, after postcomposition the full fibre box for a given
base point lies in the chart of any incident piece. The maximum
of the finitely many bounds therefore controls the seminorm
in the fibre, with no comparison of distinct base points.
The relative smoothing equation in Lemma~\ref{smooth}, written
in a single chart variable, has joint $C^{k,\alpha}$ regularity
by the fixed transitions and the already regular region. Its
implicit inverse has that regularity as well, by adjoining
the base variables and using the inverse derivative calculation
above. The intervening concordance only needs the continuous
parameter bounds.

In particular each call of Proposition~\ref{fill} starts with
joint regularity, using Lemma~\ref{smooth} on a cell boundary
first as in Corollary~\ref{cells}. The substitution depending
on the fibre in Section~\ref{stairs} therefore acts on jointly
regular charts. Rounding, compression, restriction to a slab
and gluing on open product collars preserve that property in
recursive calls. Thus the edge atlas $\mathcal E$ of
Section~\ref{squares} is jointly $C^{k,\alpha}$ in $(s,x)$
before transport. A local transport from $s_0$ to $s$ is
$K(s,\cdot)^{-1}K(s_0,\cdot)$, with the inverse taken on the
chosen branch. Adjoining $s$ to the chart gives joint regularity
of this inverse. Finite chains give the same regularity for
$U(s)$, including its mixed derivatives.
For the absolute theorem one starts with smooth elementary data.
The two thresholds for the placements are $3$ and $6$.
Thus $r<3$ works throughout. If the smooth plane atlas is
supplied on $C_2$, the first placement is omitted and $r<6$
suffices, including for the comparison over the four-dimensional
cylinder ends, which takes place in rank five.

\paragraph{Smooth version.}
With all vertical derivatives continuous and fixed transitions
smooth, the same smoothing and induction give jointly smooth
edge charts and transports. For the algorithm of
Appendix~\ref{newton}, use effective bounds at every requested
order. On the finite patches of Section~\ref{bounds} differentiate
the local inverse equations with time adjoined, using the
recorded inverse bounds. In the smoothing equation differentiate
the fixed transitions and the already regular terms. Finite
composition then supplies joint bounds for each input path.

Identify the open box smoothly with $\R^q$, and enclose the
common compact support of the given smooth path $u$ in a
precompact open ball $B$. For $q\ge2$ the external input
\cite[Proposition~2]{HRT} gives six compactly supported smooth
fields $X_\nu$ on $\R^q$, a $c^\infty$-open identity neighbourhood
in $\mathrm{Diff}_c^\infty(B)$ and smooth maps $\sigma_\nu$ on
that neighbourhood with values in $\mathrm{Diff}_c^\infty(\R^q)$.
The identity and factorization properties are displayed below,
with diffeomorphisms of $B$ extended by the identity. The fragments
$g_m(s)=u(mt(s)/M)u((m-1)t(s)/M)^{-1}$ are uniformly small
in the neighbourhood of \cite[Proposition~2]{HRT} for large $M$.
Indeed $(a,b')\mapsto u(a)u(b')^{-1}$ is a smooth family in
$\mathrm{Diff}_c^\infty(B)$, extending past the parameter
square by the end collars. The preimage of that neighbourhood
is open and contains the compact diagonal. The proposition gives
\[
  g_m(s)=\prod_{\nu=1}^6
             [\,\sigma_\nu(g_m(s)),\exp X_\nu\,],
              \qquad \sigma_\nu(\mathrm{id})=\mathrm{id},
\]
with smooth dependence and fixed compactly supported smooth
fields $X_\nu$. These smooth curves have common compact support
on the compact parameter interval by the characterization of
smooth curves in \cite[\S1, first paragraph]{HRT}. The constant
end extensions give curves on all of $\R$. Returning
to the original box therefore leaves positive collars.

Substitute $\exp((1-\lambda+\lambda t(s))X_\nu)$ for the
second factors. The products stay fixed on both end collars,
since the first factors start at the identity and the final
second factors are unchanged. At $\lambda=1$ all letters start
at the identity. The last word deformation in Section~\ref{paths}
and the square cancellations apply smoothly. In dimension two
construct the plane atlas on $C_2$ one cell at a time. The
boundary sphere data are smooth, whereas the disk frame
$(z,\sqrt{1-|z|^2})$ need only be continuous at the boundary.
Attach in continuous parameters with all vertical derivatives
continuous. Apply the smooth version of Lemma~\ref{smooth}
on $C_1$ before pulling back to the next attaching sphere,
and again on $C_2$ after the last attachment. The remaining
calls are in dimension five, with the same separation of cell
attachment from joint smoothing. This proves the smooth assertion.
The local right inverse in the
cited theorem is an external input. The numerical estimates of
Section~\ref{bounds} concern the disjoint copies construction and
do not provide an algorithm for evaluating that right inverse.
Proposition~\ref{newword} factors individual paths and gives
the same word homotopy without computing a local right inverse.
\end{proof}

\appendix
\section{A quantitative smooth word construction}\label{newton}

We construct the factorization needed for a single smooth path
in Section~\ref{regularity}. We make no assertion of a smooth
local right inverse on an open set of diffeomorphisms.
The circle factorization is motivated
by \cite[Theorem~3 and Propositions~1--2]{HRT}. We supply a
particular iteration, including bounds in the parameter derivatives.
The estimates use $D=q+1\le6$, counting one time variable.
In particular there is no further family parameter in dimension
five. All claims about
computing smooth maps assume evaluation of derivatives to arbitrary
finite order, effective bounds on the indicated compact sets,
and specified support and collar margins.

\begin{proposition}\label{newword}
Let $2\le q\le5$. Let $U(s)$ be a jointly smooth path of
diffeomorphisms of an open box in $\R^q$, starting at the
identity, constant on end collars and supported in a common compact
subset. There is a construction of
\[
           U(s)=\prod_i[P_i(s),Q_i],\qquad
           [P,Q]=PQP^{-1}Q^{-1},
\]
with $4qM$ factors for an integer $M$ chosen below.
The $P_i$ start at the identity and are constant on smaller end
collars. Each $Q_i$ is the endpoint $Q_i^{(1)}$ of a smooth
isotopy from the identity. In the annular coordinates below
these isotopies are $D_0^{\tau\chi}$ or $R_{\tau\chi\alpha}$,
$0\le\tau\le1$, extended by the identity off the annulus.
All these maps are supported in one compact subset of the box,
possibly larger than the original support. They are computable
in every requested finite derivative norm under the stated data.
\end{proposition}

\subsection{Circle equation with parameters}

Notation in this appendix is local. In particular $D$ counts
variables, $N$ is a Fourier cutoff, $\alpha$ is a rotation number
and $H$ is a scalar weight. The indexed maps $H_i$ below are
partial products in the box.
Use $D\le6$ variables $(\theta,p)\in\mathbb T^1\times\mathbb T^{D-1}$,
where $\mathbb T=\R/\mathbb Z$. Norms $\|\cdot\|_j$ are the
maximum of the suprema of all partial derivatives of order at
most $j$, including order zero. For lifts
$g_p(\theta)=\theta+f(\theta,p)$ with smooth periodic $f$ assume
\[
             \|f\|_{512}\le1,\qquad
              2\|f\|_0\le N_0^{-72}.
\]
The integer $N_0$ below depends only on $D$. Write
$\alpha=\sqrt2-1$, $R_a(\theta)=\theta+a$,
$u_+(\theta,p)=u(\theta+\alpha,p)$, and use angle brackets
for the mean in $\theta$. We seek
\[
 g_pR_\alpha=R_{\lambda(p)}h_pR_\alpha h_p^{-1},
               \qquad h_p(\theta)=\theta+u(\theta,p).
\]
Start with $u_0=0$ and use $N_{k+1}=\lceil N_k^{4/3}\rceil$.
At step $k$ write $u=u_k$, $N=N_k$ and define
\[
 \begin{aligned}
 H&=1+\partial_\theta u_+,&
 S&=u-u_++f(\theta+\alpha+u,p),\\
 \lambda&=\langle S/H\rangle/\langle1/H\rangle,&
 E&=S-\lambda,\qquad F=E/H .
 \end{aligned}
\]
Then $\langle F\rangle=0$. Truncate the Fourier series in
\emph{all} variables at $|\nu|_\infty\le N$, denoting this
operator by $T_N$. Put
\[
 w=\sum_{\substack{|\nu|_\infty\le N\\\nu_1\ne0}}
   \frac{\widehat F(\nu)e^{2\pi i\nu\cdot(\theta,p)}}
        {e^{2\pi i\nu_1\alpha}-1},\qquad
 u_{k+1}=u+(1+\partial_\theta u)w .
\]
This gives a real polynomial in the trigonometric functions,
and $w_+-w=T_NF$.

\paragraph{One step.}
Suppose $\|u\|_1\le1/4$. Set $\epsilon_k=\|E\|_0$ and
$m=\max(1,\deg u)$, using coordinate degrees. For $N_0\ge16$
the frequencies at least double from one cutoff to the next,
so $m\le2N^{3/4}$ and the new degree is at most $2N$.
For $l\ne0$ take the nearest integer to $|l|\sqrt2$ and
rationalize the difference. Its absolute value is at least
$1/((2\sqrt2+1/2)|l|)$, whence
$|e^{2\pi i l\alpha}-1|^{-1}\le |l|$ by the chord bound.
Since $H\ge3/4$ this gives
\[
       \|w\|_0\le c_D N^{D+1}\epsilon_k,\qquad c_D=2\cdot3^D .
\]
A trigonometric polynomial of coordinate degree $m$ has each
first partial derivative bounded by $18m$ times its supremum.
Indeed in one variable the maximum principle applied to the
polynomial obtained by multiplying by $z^m$ and to its reversal,
$z=e^{2\pi i\theta}$, bounds growth by
$e^{2\pi m|\operatorname{Im}\theta|}$. Use Cauchy's estimate at
radius $1/(2\pi m)$ and $2\pi e<18$. Iterating gives
\begin{equation}\label{ninc}
 \|u_{k+1}-u_k\|_j\le 2c_D36^jN^{D+1+j}\epsilon_k .
\end{equation}

For explicit tail constants majorize derivatives of exact order $j$
after division by $(18m)^j$ by a sequence $a_j$. Products use
$(a*b)_j=\sum_{i=0}^j\binom ji a_i b_{j-i}$. For a reciprocal
with denominator of absolute value at least $1/2$, differentiating
the product with its inverse gives the majorant $b=\mathcal I(a)$,
\[
       b_0=2,\qquad b_j=2\sum_{i=1}^j\binom ji a_i b_{j-i}.
\]
Averaging preserves bounds. Use the sequences
\[
 h_j=2,\quad b=\mathcal I(h),\quad
 s_j=1+\sum_{\pi}(2D)^{|\pi|}\|f\|_{|\pi|},\quad
 K=\big(s+(s*b)*\mathcal I(b)\big)*b ,
\]
where $\pi$ runs over set partitions of $j$ labelled slots,
including the empty partition for $j=0$. The polynomial estimate
on $\partial_\theta u$ gives $h$ for $H$. For $S$, the inner
map $(\theta+\alpha+u,p)$ has each positive order $i$ derivative
bounded by $2(18m)^i$. Each block of the chain rule selects
one of $D$ components, giving $s$. Both $H$ and $\langle1/H\rangle$
exceed $1/2$, hence $K$ majorizes $F$. For integer $r>D$,
integrate each coefficient by parts $r$ times in a coordinate
of maximum frequency. The shell of radius $l$ has at most
$2D(3l)^{D-1}$ points. Summing and using $m\le2N^{3/4}$ gives
\[
 \|(I-T_N)F\|_0\le C_r N^{D-r/4},\qquad
                   C_r=2D3^{D-1}36^rK_r .
\]

With $S_{\rm new}$ evaluated at $u_{k+1}$ but $\lambda$ still
the old mean, Taylor's formula reads
\[
 S_{\rm new}-\lambda=H(I-T_N)F+(\partial_\theta E)w+\mathcal R,
 \qquad |\mathcal R|\le \tfrac12\|f\|_2|(1+\partial_\theta u)w|^2 .
\]
Indeed $(1+f_\theta(\theta+\alpha+u,p))(1+\partial_\theta u)
=H+\partial_\theta E$. The estimate
$\|\partial_\theta^2u\|_0\le18m/4$ gives
$\|\partial_\theta^2E\|_0\le16m$. A one-variable difference
quotient with Taylor remainder gives
$\|\partial_\theta E\|_0\le2\sqrt{\epsilon_k\|\partial_\theta^2E\|_0}
\le12N\sqrt{\epsilon_k}$. Provided $\|u_{k+1}\|_1\le1/4$,
replacing $\lambda$ by the new positive-weight mean at most
doubles the resulting bound. Thus
\begin{equation}\label{nstep}
 \epsilon_{k+1}\le4C_r N^{D-r/4}
       +24c_D N^{D+2}\epsilon_k^{3/2}
       +4c_D^2 N^{2D+2}\epsilon_k^2 .
\end{equation}

\paragraph{Closing the induction.}
Use $r=512$ with all input bounds in $s$ set to one for the
constant $C^*_{512}$. Choose the least power of two $N_0$ with
\[
 N_0\ge16,\quad N_0^4\ge 2^{72}
    (4C^*_{512}+24c_D+4c_D^2),\quad
                   4c_D36\,N_0^{-64}\le1/4 .
\]
Initially $\epsilon_0\le2\|f\|_0\le N_0^{-72}$. Assuming
$\epsilon_i\le N_i^{-72}$ through $i=k$, first use
\eqref{ninc} to bound $\|u_{k+1}\|_1$ by
$2c_D36\sum_{i=0}^k N_i^{-64}\le1/4$. The three exponents
in \eqref{nstep} are then at most $-122,-100,-130$, respectively.
Consequently $\epsilon_{k+1}\le 2^{-72}N^{-96}\le N_{k+1}^{-72}$.

Starting at $(B,A_B)=(72,1)$, improve the estimate
$\epsilon_k\le A_B N_k^{-B}$ for all $k$ by setting
\[
 \begin{aligned}
 B'&=\lfloor 9B/8-6\rfloor,\qquad
 r=\lceil4(D+4B'/3)\rceil,\\
 A_{B'}&=\max\{N_0^{B'-72},
    2^{B'}(4C_r+24c_D A_B^{3/2}+4c_D^2 A_B^2)\}.
 \end{aligned}
\]
Here $C_r$ uses actual derivative bounds, with no smallness
requirement at high orders. The exponents $D-r/4$,
$D+2-3B/2$ and $2D+2-2B$ are at most $-4B'/3$.
Equation~\eqref{nstep} gives the improved estimate for $k\ge1$,
and the first term of the maximum handles $k=0$. Since $B$
grows without bound, for each $j$ choose $B>D+1+j$.
The sum of \eqref{ninc} yields
\begin{equation}\label{ntail}
       \|u_\infty-u_k\|_j\le
                4c_D36^j A_B N_k^{D+1+j-B}.
\end{equation}
The limit is jointly smooth with $1+\partial_\theta u_\infty
\ge3/4$, and $E_k\to0$ gives the required equation with
$h_p=\id+u_\infty$. Taking an unweighted mean in this equation
before composing on the right with $h_p^{-1}$ gives
$\lambda(p)=\langle f(\theta+\alpha+u_\infty,p)\rangle$.
In particular $|\lambda|\le\|f\|_0$.

\subsection{Normalization and four commutators}

Replace $h_p$ by $h_p^*=h_p R_{-\langle u_\infty\rangle}$.
Its displacement has zero mean and the equation is unchanged.
The normalized solution is unique for each fixed input lift.
Indeed if $\lambda_1<\lambda_2$, the increasing lifts give
\[
 h_1^{-1}R_{-\lambda_2}g_pR_\alpha h_1
       < h_1^{-1}R_{-\lambda_1}g_pR_\alpha h_1=R_\alpha .
\]
The left side, also conjugate to $R_\alpha$, has displacement
at most $\alpha-\gamma$ for some $\gamma>0$ by periodicity.
Its $l$th iterate therefore has displacement at most
$l(\alpha-\gamma)$, whereas any such conjugate has displacement
$l\alpha+O(1)$. For equal $\lambda$ the two solutions differ
on the right by a translation since their quotient commutes
with an irrational rotation. The mean condition fixes it.
Thus $(\lambda(p),h_p^*)$ depends only on the single function
$f(\cdot,p)$. In particular the outcome at $p$ is independent
of the periodic extension at other parameters, is constant on
time collars of the input and equals $(0,\id)$ where $f(\cdot,p)=0$.
These are statements about the limit. The truncated Fourier
sums need not preserve support or collars.

Identify the circle with $\RP^1$ by
$\theta\mapsto[\cos(\pi\theta):\sin(\pi\theta)]$.
Write $U_a,L_b$ for upper and lower unipotent two by two
matrices with off-diagonal entries $a,b$, respectively, and
$D_0=\diag(2,1/2)$. With
$a=-\tan(\pi\lambda/2)$ and $b=\sin(\pi\lambda)$,
direct multiplication gives $R_\lambda=U_aL_bU_a$ on the
circle. Conjugation by $D_0$ multiplies the upper and lower
parameters by $4$ and $1/4$. We obtain
\[
 g_p=[U_{-a/3},D_0]\,[L_{4b/3},D_0]\,
                     [U_{-a/3},D_0]\,[h_p^*,R_\alpha].
\]
The second factors on this circle have paths $D_0^\tau$ and
$R_{\tau\alpha}$. We cut these paths off in the box below.

\subsection{Reduction of the box and evaluation}

\begin{proof}[Proof of Proposition~\ref{newword}]
For each $i$ choose a different index $j$, for example its cyclic
successor. Rotate by $t$ radians according to
\[
  (\Phi_i^t x)_i=x_i\cos t+(1+x_j)\sin t,\qquad
  1+(\Phi_i^t x)_j=(1+x_j)\cos t-x_i\sin t ,
\]
fixing the other coordinates. Set
$\Phi(x,a)=\Phi_q^{a_q}\cdots\Phi_1^{a_1}x$.
Then $D_a\Phi(0,0)=I$. Use $c=1/100$. On $|x|,|a|\le2c$,
the point just before rotation $i$ has length at most
$|x|+\sum_{l<i}|a_l|$, since the displacement of the shifted
origin in one step is at most $|a_l|$. The $i$th derivative
column is the infinitesimal rotation evaluated just after step
$i$, transported by the remaining linear rotations. Equivalently
evaluate just before that step and include the linear part of
step $i$, since the generator commutes with the rotation.
Its difference from $e_i$ has length at most
$|x|+\sum_l|a_l|$. Thus
$\|D_a\Phi-I\|\le2c(q+1)\sqrt q<1/2$ by the Frobenius norm.
Map the box diffeomorphically to
$\R^q$ by coordinate tangents and scale to place the original
compact support in $|x|<c$. Write $V(s)$ for the conjugated
path. Take smooth nondecreasing $t(s)$ equal to $s$ off the
end collars and zero and one on smaller collars, using equal
collar widths and $t(1-s)=1-t(s)$. Thus
$V(t(s))=V(s)$. For $1\le l\le M$ use
\[
          g_l(s)=V(lt(s)/M)\,V((l-1)t(s)/M)^{-1}.
\]
Their product in decreasing index order is $V(s)$. They tend
uniformly to the identity in each fixed joint derivative norm
as $M$ grows. Indeed $V(\xi t(s))V(\zeta t(s))^{-1}$ is the
identity on the diagonal $\xi=\zeta$. Integrating its
$\xi$-derivative from $\zeta=(l-1)/M$ to $\xi=l/M$ after
any fixed number of $(s,x)$ derivatives gives a uniform bound
times $1/M$.

For each $g=g_l$ solve $\Phi(x,a)=g(s,x)$ by iterating
$a\mapsto a+g(s,x)-\Phi(x,a)$ from zero on $|a|\le c$,
$|x|\le2c$. The derivative estimate makes this a contraction
of factor at most $1/2$. The bound $\|g-\id\|_0\le c/2$ ensures
it maps the ball into itself, using Euclidean length for displacement.
The solution is smooth by implicit differentiation and zero
off the support. Extend it by zero. The partial products
$H_i(x)=\Phi_i^{a_i(s,x)}\cdots\Phi_1^{a_1(s,x)}x$ with
$H_0=\id$ are close to the identity with
$\|D_xH_i-I\|<1/2$ for large $M$. They are global
diffeomorphisms by the contraction principle. Each
$V_i=H_iH_{i-1}^{-1}$ preserves the circles of $\Phi_i$ and
rotates a point $x$ by $a_i(s,H_{i-1}^{-1}x)$ radians.
We have $V_q\cdots V_1=g$.

On its annulus use coordinates
\[
 x_i=(1+r)\sin(2\pi\theta),\quad
 1+x_j=(1+r)\cos(2\pi\theta),\quad
 |r|<1/4,\quad |x_k|<1/4\quad(k\ne i,j).
\]
Here $f=a_i(s,H_{i-1}^{-1}x)/(2\pi)$. Since $H_{i-1}$ is a
diffeomorphism equal to the identity off $B_c$, it maps $B_c$
onto itself. The function $f$ is therefore zero where
$|r|\ge c$ or any remaining $|x_k|\ge c$. Extend by zero to
unit transverse circles. Reflect time to $[1,2]$ and use $s/2$
as the periodic variable. This is smooth because of the
smaller end collars. Now $D=q+1\le6$.

For each candidate power of two $M$ check the following
inequalities in order for all fragments and rotations.
\[
 \|g-\id\|_0<c/2,\qquad \|D_xH_i-I\|<1/2,\qquad
 \|f\|_{512}<1,\qquad 2\|f\|_0<N_0^{-72}.
\]
Check the first two on the full segments
$(l-1)/M=\zeta\le\xi\le l/M$. The implicit solutions then
exist there. Near the compact diagonal they depend smoothly
on both coefficients and $f$ vanishes on the diagonal.
Thus the last two norms at the endpoints are bounded by the
corresponding norms of $\partial_\xi f$ on the segments
divided by $M$. The bounds include the rescaled time variable.
At stage $j$ refine the tests for the first $j$ candidates,
advancing each only after the previous test succeeds. All
sufficiently large candidates pass strictly, so equality for
an earlier one cannot stop the search.

Apply the circle formula above. Choose a smooth cutoff $\chi$
of $r$ and the remaining spatial coordinates, equal to one for
$|r|,|x_k|\le1/10$ and zero near the annulus boundary. Thus
$Q_i=D_0^\chi$ or $R_{\chi\alpha}$ there, independent of $s$.
On every circle
where $\chi\ne1$, the first factors are the identity throughout,
by uniqueness. Cutoff therefore preserves the formula. Extend
all factors by the identity off their annuli. This gives
$4qM$ commutators. For a rotation in coordinates $i,j$ every
factor and isotopy is supported in
\[
 \{|x_i|\le5/4,\ -9/4\le x_j\le1/4,\ |x_k|\le1/4\ (k\ne i,j)\}
                \subset [-9/4,9/4]^q ,
\]
since $1+r\le5/4$. Pull this last cube back by the scaled
tangent coordinates to choose the new support margins in
Section~\ref{squares}.

\paragraph{Errors in one finite step.}
First use exact $f$ and exact integration. Compare two input
polynomials at the same step
of degree at most $2N^{3/4}$, each of norm $\|\cdot\|_1\le1/2$,
with difference of norm $\delta$ in this metric. Then $H$
lies between $1/2$ and $3/2$, $|S|\le2$, and the differences
of $S$ and $1/H$ are bounded by $3\delta$ and $4\delta$.
Subtract the two equations $\langle(S-\lambda)/H\rangle=0$.
Using $|S-\lambda|\le4$ gives a bound
$(6+16)(3/2)\delta=33\delta$ for the difference of the means
$\lambda$. Thus the difference of the two functions $F$ is
at most $88\delta$ and $|F|\le8$. Summing the Fourier estimates
and differentiating the resulting polynomials as above gives
an error in the updated $j$-norm of at most
\[
        (36N)^j(1+140\cdot3^D N^{D+1})\delta.
\]

Now fix the approximate input polynomial and bound the additional
errors against its exact update. To evaluate $f$ at $y$, let
$\tilde x$ approximate $H_{i-1}^{-1}y$ and $\tilde a$ approximate
$a(s,\tilde x)$. Suppress $s$ and bound the two residuals by
\[
 |H_{i-1}(\tilde x)-y|\le e_H,\qquad
 |\Phi(\tilde x,\tilde a)-g(\tilde x)|\le e_\Phi .
\]
The two contractions give errors at most $2e_H$ and $2e_\Phi$
respectively, using $|\tilde a|\le c$ on the solve region and
the zero extension elsewhere. The first residual includes the
error in evaluating the partial product by the second solve.
With $L_a=2(1+\|D_xg\|_0)$ we have $\|D_xa\|_0\le L_a$ by
implicit differentiation, since $D_x\Phi$ at fixed $a$ is
orthogonal. Thus at a fixed argument the sample error in $f$
is at most $(e_\Phi+L_a e_H)/\pi$ before final rounding.
Add the sum of absolute coordinate errors in the torus argument
using $\|f\|_1\le1$. Denote a bound including rounding by
$\eta_f$. Higher derivatives are bounded
by repeated implicit differentiation with inverse norms at most
two.

The majorants above remain valid for $\|u\|_1\le1/2$ since
$H\ge1/2$ and $\langle1/H\rangle\ge2/3$. For the two mean
integrands $S/H,1/H$ and for the Fourier integrand of $F$
respectively, bounds on each first partial are
\[
 L_0=18m\max\{(s*b)_1,b_1\},\qquad
 L_1=18mK_1+2\pi NK_0 .
\]
Here $s,b$ are the majorant sequences. Use one sample per
mesh cell. Let $\mu\le1/6$ cover the mesh error $L_0/n_0$
and arithmetic errors in each mean, apart from the sample
error in $f$. The numerator and denominator errors are then
at most $2\eta_f+\mu$ and $\mu$. The computed denominator
is at least $1/2$, so before rounding the quotient the error
in $\lambda$ is at most $4\eta_f+6\mu$ by $|\lambda|\le2$.
This gives $10\eta_f+12\mu$ for the error in $F$. Thus each
Fourier coefficient has error at most
\[
        e_F=10\eta_f+12\mu+DL_1/n_1+e_{\rm ar},
\]
where $1/n_0,1/n_1$ are mesh widths and $e_{\rm ar}$ covers
the remaining sample and integration arithmetic, including
quotient rounding. The mesh bounds follow by varying one
coordinate at a time inside each cell.

Put $\Sigma_N=3^DN^{D+1}$. The sum of the absolute inverse
divisors is at most $(2N+1)^{D-1}N(N+1)\le\Sigma_N$.
The total error in the updated $j$-norm is therefore bounded by
\[
 (36N)^j\bigl((1+140\Sigma_N)\delta
              +\tfrac32\Sigma_N e_F+e_P\bigr),
\]
where $e_P$ bounds the sum of absolute output coefficient
errors from divisor evaluation and polynomial arithmetic.
Indeed $\|1+\partial_\theta u\|_0\le3/2$, and the error
polynomial has degree at most $2N$. Keep conjugate coefficients
paired. The exact iterates lie in the smaller ball of radius
$1/4$. For a fixed finite prefix refine the interval bounds
until all propagated $C^1$ errors are below $1/4$ and the
final polynomial has the requested precision, then add
\eqref{ntail}. All local errors can be made arbitrarily small
in this finite recurrence. Use one extra derivative in
\eqref{ntail} for evaluation at moving arguments. Inversion of
$h_p$ uses $\xi\mapsto y-u_\infty(\xi,p)$ with contraction
factor at most $1/4$. Derivatives follow by implicit
differentiation with denominator at least $3/4$.
This also gives bounds for subsequent nested calls, each of
which may request substantially higher derivatives of its input.
\end{proof}

To obtain the word homotopy, replace both occurrences of $Q_i$
in each commutator by $Q_i^{(\tau)}$ at isotopy time
$\tau=1-\eta+\eta t(s)$ for $0\le\eta\le1$. The product
is fixed at each end throughout. At $\eta=1$ all letters start
at the identity, so the final word deformation of
Section~\ref{paths} applies. This supplies a smooth alternative
in dimensions two and five with no practical complexity claim.
For $D=6$ the recurrence gives $N_0=2^{2211}$. If one uses
$\|f\|_0\le A/M$ with a uniform bound $A$ for
$|\partial_\xi f|$, the last strict test alone is ensured by
$M>2^{159193}A$. For $A=1$ this sufficient threshold exceeds
$10^{47921}$. The identity path already passes with $M=1$.
As an independent way to evaluate the constants, write an
exponential generating function for each majorant sequence.
With $v=\exp(z)-1$ the reciprocal recurrences give
$b=2/(1-4v)$ and $\mathcal I(b)=2(1-4v)/(1-20v)$.
Hence $K=10s/(1-20v)$,
allowing the calculation with integers truncated at order $512$.

\section{Reduction to a single active coordinate}\label{anglesred}

Here is a different way of performing the cube step of
Proposition~\ref{fill}. It replaces all but the last active
coordinate by angles of iterated revolutions. Arbitrarily long
angle intervals are useful even for input given only on a small
box. The construction needs just one local inverse at the end.
The statements in this section concern counts of base prisms,
not the number of open chart domains or the cost of the final
one-coordinate step.
Here $h$ denotes the last active coordinate. The symbols
$m,\delta,M,H$ below are local to this section.

\begin{proposition}\label{longangles}
Let $2\le a\le q$ and $1\le p\le a+1$ in the cube problem of
Proposition~\ref{fill}. Write $m=\min(p,a-1)$ and $k=p-m$.
After smooth substitutions there are $2m$ prism fillings
and just one remaining cube problem of dimension $k$ when $k>0$.
As in Proposition~\ref{fill}, the returned concordance for the
original problem is relative to smaller positive base and passive
collars. The remaining problem, if present, has fibre rank $q$, one active
coordinate, and horizontal collars at both ends of all other
coordinates. The three cases are as follows.
\begin{itemize}
\item For $p<a$ there are only $2p$ prisms, with no staircase.
\item For $p=a$ the remaining base is an interval.
\item For $p=a+1$ the remaining base is one square.
\end{itemize}
The substitutions and the $2m$ fillings preserve joint $C^2$,
$C^{2,\alpha}$ or smooth regularity. The regularity of the remaining
step is the one supplied by its own construction. For $k\le1$
the whole cube step preserves smoothness. When $k=2$ the word
construction and its regularity hypotheses are still needed.
\end{proposition}

\begin{proof}
\par\smallskip\noindent\textit{Long coordinates inside a fixed box.}
Write $B=B_{\rm p}\times B_{\rm a}$ for the passive and active
factors. Let $c$ be the centre of $B_{\rm a}$ and let $b_0$ be its
shortest side length. Set $\delta=\min(1,b_0/2^{a+1})$.
Starting at $V_1=h\in[-1,1]$, put, for $1\le j<a$ and $v=V_j$,
\[
 V_{j+1}=\big((2^j+v_1)\cos z_j,\ (2^j+v_1)\sin z_j,\
                         v_2,\ldots,v_j\big),\qquad
 E(z,h)=c+\delta V_a .
\]
Here $z_j\in[-H/2,H/2]$ and $H\ge 2$ is arbitrary for now.
Every component of $V_j$ has modulus at most $2^j-1$.
Thus $E$ has image in the interior of $B_{\rm a}$. At a revolution
the old differential is followed by a linear isometry on its
columns, and the new column is perpendicular with length at least
one. It follows that
\[
             \|(DE)^{-1}\|\le\delta^{-1}
\]
independently of $H$, also for the inverse applied to the full
active part of a vector. Pull the atlas back by the identity on the
passive variables and by $E$ on the new active box. Denote the
resulting charts by $K$, and their source charts by $K^0$.
All conditions on the atlas, including fixed transitions and
horizontality, are local on the source, so no injectivity of $E$
is required. When $p<a$ one can perform the same construction
in just $p+1$ active variables and carry along the unused ones
unchanged. We give the uniform formula in all $a$ variables.

\par\smallskip\noindent\textit{The moving support.}
For a base variable $u\in I^p$ let
\[
  M\ge\sup\big\|(D_yK^0)^{-1}D_uK^0\big\|,\qquad
        H\ge2+512M/\delta ,
\]
where $y$ includes the passive coordinates. This ratio is independent
of a fixed target change and bounded by compactness. Thus
$\|(D_{(y_{\rm p},z,h)}K)^{-1}D_uK\|\le M/\delta$,
since $\delta\le1$.
For $i\le m$ set $x_i=2u_i-1$ and define
\[
 \begin{gathered}
 \theta(x)=\operatorname{sgn}(x)\beta(2|x|-1/2),\qquad
 \theta(0)=0,\\
 f(v)=\beta(4v+1/2),\qquad
 d(z)=\beta(4z/H+1/2)-1/2 .
 \end{gathered}
\]
First deform $u_i$ linearly to $f(\theta(x_i))$. Then replace
these $m$ arguments of $K$ by
\[
                  W_i=f(\theta(x_i)-t d(z_i)),\qquad 0\le t\le1 ,
\]
leaving the other $k$ arguments unchanged. Give each deformation
the usual time plateaus. Throughout both deformations a collar
of the original base boundary is horizontal. Indeed for
$|x_i|\ge3/4$ the final argument is the corresponding endpoint
for all $t$, and the first interpolation only moves $u_i$ closer
to its endpoint there. For an original base width $w$ one retains
$\min(w,1/8)$ in the $u$ coordinates. All original passive
collars also persist.

Let $D_{\rm f}$ denote the fibre differential in the new box.
For the second deformation $\|D_{\rm f}W\|\le256/H$ by
$\max|\beta'|\le4$ and the diagonal form. The full vertical
derivative is
\[
 D_{\rm f}K\big(I+(D_{\rm f}K)^{-1}D_uK\,D_{\rm f}W\big)
\]
with $K$ evaluated at the new arguments. The perturbation has norm
strictly below $1/2$. This works for arbitrary input charts and
requires no bound on their separate condition numbers under
fixed target changes. For the unmodified base coordinates the
new ratio bound is $2M/\delta$.

\par\smallskip\noindent\textit{The single remaining problem.}
At $t=1$ the last slice is a normal product near $x_i=0$
because $\theta$ is constant there. On $x_i\ge0$ it is horizontal
when $z_i$ is near $-H/2$, and on $x_i\le0$ it is horizontal
when $z_i$ is near $H/2$. Indeed $d=\mp1/2$ there,
so $f$ is the constant endpoint on the corresponding half and
in an open neighbourhood of it. The half-cube is horizontal
for $z_i\le-H/8$ or $z_i\ge H/8$, respectively. We use only
the end strips of width $H/8$ inside these regions.
The original boundary chart there
is a horizontal chart in \emph{all} base variables. Its pullback
by the fixed fibre map is a chart independent of the base.

On the central face $x_1=\cdots=x_m=0$, both end strips of
each used angle are therefore passive. If $k>0$ then $m=a-1$
and only $h$ remains active. This is exactly the one-coordinate
problem, on the full closed box in the new variables. Apply only
the $a=1$ case of Sections~\ref{stairs}--\ref{paths}. Its output
preserves smaller positive end strips simultaneously. If $k=0$,
the central face is a point, at which any chart with invertible
fibre derivative represents the horizontal atlas. Use its
horizontal time product.

\par\smallskip\noindent\textit{Returning through the $2m$ prisms.}
In descending order $i=m,\ldots,1$, take the face
$x_1=\cdots=x_{i-1}=0$ and its two halves cut at $x_i=0$.
In each half use the last slice as the bottom, the horizontal
atlas as the top, the already constructed common concordance at
$x_i=0$, and the horizontal boundary product on every exterior
side. Normal products along their intersections follow from
the plateaus at zero, the horizontal outer collars, and the
time collars of the common concordance. Use the same full time
interval on the two halves. Their common central face is used
only once.

We fill each half-prism directly with
an \emph{endpoint} as wall. The two halves choose respectively
the indicated endpoints $c_i$ of the $z_i$ interval. Throughout
the boundary atlas the strip at $c_i$ is horizontal. The old
strips are those of the original passive variables and \emph{both}
ends of each $z_j$ for $j<i$. They too are horizontal throughout
the boundary. Take $e>0$ less than all these widths and a quarter
of the shortest fibre length. Use a smooth product cutoff $\psi$
of the old variables, zero within $e/4$ of any old endpoint and
one beyond $e/2$ of all such endpoints. Use $1$ for an empty
product. For $0\le\lambda\le1$ let $A_\lambda$ change only
\[
 z_i\longmapsto z_i+\lambda\psi\big(1-e/(4H)\big)(c_i-z_i).
\]
Its determinant is at least $e/(4H)$ and it maps the box into
itself. At $\lambda=1$ its image is horizontal for the whole
boundary atlas, either by distance at most $e/4$ from $c_i$
or by an unchanged old coordinate. For every $\lambda$ the map
is the identity within $e/4$ of each old endpoint.
The strip at $c_i$ is two-sided. On the bottom, $d$ is constant
past that endpoint, and the common wall retains two-sided passive
collars. Thus the same charts work just beyond $c_i$, where
$A_\lambda$ can take values outside the closed box.

Here is the gluing detail. Use unit coordinates $s_j$ on the
base prism, including its time coordinate. Choose $0<\gamma<1/8$
with $3\gamma$ less than every available normalized collar width.
Use common minima for $\gamma$ and $e$ on the two halves.
On the band of least face distance $d_*<\gamma$ clamp coordinates
by $\kappa(t)=t\beta((t-\gamma)/\gamma)$ for $0\le t\le1/2$ and
$\kappa(t)=1-\kappa(1-t)$ on the other half. This maps into the boundary.
Each open patch of distance less than $\gamma$ from a particular
facet maps into that facet, and overlapping prescriptions agree
on the common face. Within $2\gamma$ of any subface the facet
atlas is already pulled back from that subface. Clamping the
normal coordinates therefore leaves the boundary atlas unchanged.
At corners one may use the common subface charts composed with
the smooth remaining coordinates. Pull back the boundary charts by
the clamped base map and the fibre map $A_\lambda$, with
\[
 \lambda=\prod_j \beta(4s_j/\gamma-2)
                    \beta(4(1-s_j)/\gamma-2).
\]
This is zero for $d_*\le\gamma/2$ and one for $d_*\ge3\gamma/4$.
Consequently the boundary products are retained, and on the
overlap $3\gamma/4<d_*<\gamma$ the fibre map is fixed with image
in the horizontal part of the boundary atlas. The horizontal
chart extends across the open core. The two halves agree by
normal projection near their common side. In each half the returned
normal products and time collars have width $\gamma/2$ in unit
coordinates, the exterior sides are horizontal there, and the old
end strips retain width $e/4$. In the whole split coordinate use
the smaller width $\gamma/4$. Use these returned widths in choosing
the next $\gamma,e$, taking finite minima on common faces.
The moving cutoff need not preserve the current wall in the interior.
This proves the return step, including all corners.

\par\smallskip\noindent\textit{Returning to the given fibre box.}
At the centre $(z,h)=(0,0)$ of the new box take the local inverse
branch of $E$. There is an explicit choice on the ball of radius
$\delta/4$ about $E(0,0)$. Undo each revolution in reverse order
by polar angle in the right half-plane and by subtracting $2^j$
from the two-coordinate norm. Before scaling, the error from the
central vector is at most $1/4$ at every step by the reverse
triangle inequality. The central first component of each pair
is at least two, so each recovered angle has absolute value
at most $\arctan(1/7)<1/2$, and $|h|\le1/4$.

Choose $0<\lambda_0<1$ so small that
$J(y_{\rm a})=E(0,0)+\lambda_0(y_{\rm a}-c)$ maps $B_{\rm a}$
inside that ball. The ball itself lies in the interior since
$\delta(2^a-1+1/4)< b_0/2$. Pull the constructed concordance
back throughout by $\Phi\circ J$, where $\Phi$ is the chosen
local branch of $E^{-1}$ on the ball above. This acts on
active variables, leaving the passive variables $y_{\rm p}$ fixed.
Denote the result by $\mathcal H$. Its initial charts are
$K^0(u,y_{\rm p},J(y_{\rm a}))$, and its last atlas is horizontal.
We must still recover the original input \emph{relative} to
the prescribed collars. A time-dependent homothety on the entire
box would move the horizontal leaves there.

Take a common relatively open collar $C$ in $(u,y_{\rm p})$
of the base boundary and all original passive endpoints.
On $C$ both the original atlas and $\mathcal H$ are horizontal
for the full active box, the latter at every time. Such a collar
exists by the preceding return step and compactness. Choose a smooth
$0\le\chi(u,y_{\rm p})\le1$ vanishing on a smaller open collar
$C'$ with $\overline{C'}\subset C$ and $\supp(1-\chi)\subset C$.
Products of one-dimensional
cutoffs suffice. Define $J_v=(1-v)\id+vJ$. Use three successive
intervals, each with its own time $t\in I$ and end plateaus.
\begin{enumerate}
\item Pull the original atlas back by
$(u,y_{\rm p},y_{\rm a})\mapsto
 (u,y_{\rm p},J_{b(t)\chi}(y_{\rm a}))$.
\item Off $\supp(1-\chi)$ use $\mathcal H$. On $C$ use the
time-independent chart $(y_{\rm p},J_\chi(y_{\rm a}))$,
which can depend on the base in the transition region.
On the open overlap $\chi=1$, so this is a fixed fibre chart of
the horizontal atlas.
\item On the entire box use the chart
$(y_{\rm p},J_{b(1-t)\chi}(y_{\rm a}))$.
\end{enumerate}
Here $b$ is a smooth step with constant end collars. On $C$
the first seam agrees because the original atlas admits the
identity chart there. Off $\supp(1-\chi)$ that seam uses exactly
$J$. At the second seam the two charts agree on $C$, and elsewhere
$J$ is fixed on the horizontal end of $\mathcal H$. The plateaus
give open overlaps in time. Where $\chi$ vanishes on a neighbourhood
all three stages are horizontal. Each active interpolation stays
inside the box by convexity. Its full vertical derivative is block
triangular, with determinant $(1-v+v\lambda_0)^a>0$, since $v$
is independent of $y_{\rm a}$. No inverse of $J$ is required.
These operations introduce no prism filling. The closed-box
substitutions extend to open neighbourhoods by compactness and
strict invertibility. This proves the proposition.
\end{proof}

\par\smallskip\noindent\textit{Length of the angle interval.}
The stated choice of $H$ is conservative. In fact $\max\beta'=2$.
For $0<s<1$, put $v=s(1-s)$ and $w=(1-2s)/(2v)$. Then
\[
 \beta'(s)=\frac{1-2v}{4v^2\cosh^2w}\le2,\qquad
 8v^2(1+w^2)-(1-2v)=(1-2v)(1-4v)\ge0,
\]
by $\cosh^2w\ge1+w^2$, with equality at $s=1/2$.
Thus $\|D_{\rm f}W\|\le64/H$. For these profiles $H>64M/\delta$
suffices for invertibility, and $H>128M/\delta$ for the relative
vertical factor to have least singular value greater than $1/2$.

These thresholds are sharp over all allowed inputs whenever the
corresponding lengths are at least two. Take $a=q=2$, $p=1$ and
$K^0(u,y)=y+M\varphi(u)(0,1)$, where
$\varphi(u)=\beta(2u-1/2)/4$. This chart is horizontal near both
base endpoints and $\max|\varphi'|=\varphi'(1/2)=1$.
At $u=1/2$, $h=-1$, $z_1=0$ we have $W_1=1/2$ and
$\partial_{z_1}W_1=-64t/H$. The relative vertical factor in
$(h,z_1)$ order is $\operatorname{diag}(1,1-64Mt/(H\delta))$.
At $t=1$ its last entry vanishes at the first threshold and
equals $1/2$ at the second. For $2\le H<64M/\delta$ it vanishes
already at $t=H\delta/(64M)$.

\par\smallskip\noindent\textit{The six-dimensional cube.}
For $T(6,5)$ Proposition~\ref{longangles} gives eight half-prisms
and one square problem. For that square the
spacing $\Delta_z$ with $z=h$ in Section~\ref{stairs} is $1/2$, and the ratio
bound $2M/\delta$ permits
\[
 L=1+\lceil64\sqrt2\,M/\delta\rceil .
\]
Here $b_0$ is the side of the chosen small fibre cube and $M$
refers to the cube input $K^0$ of the sphere-to-cube reduction,
after the pole collapse and change of stereographic coordinates,
before $J$ and with the base rescaled to $I^6$.
In particular the passage from $[-4,4]^6$ to these base coordinates
introduces a factor eight in base derivatives. A ratio bound
measured on that stereographic cube must be multiplied by eight
to obtain $M$ in this formula. A bound starting on the sphere
must also account for the preceding base maps.
With the original $2NL$ subdivision there are $(6L)^2$ small
squares before the relative word construction. With
$H\ge 2+512M/\delta$ this grid estimate is independent of the
four angle lengths. The cost of the words and their infinite
placements requires a separate analysis.
For this square the argument uses Sections~\ref{squares}--\ref{paths}
and gives joint $C^2$ regularity.

\section{The seventeen-chart Hopf input}\label{seed}

Here we specify the optional lift in Section~\ref{cones}, including
the free scale in the immersion blocks. We use the $S^3$ chain
of \cite[Theorem~7.1]{K4}. The external estimates below are
from \cite[Theorem~4.1, Proposition~4.2 and Theorem~9.2]{K4},
including the computer-assisted inequalities for $n=1,3$.
We need no $n=2$ estimate or subsequent $\SO(4)$ construction.
Theorem~\ref{relative} works for any input
lift, independently of these estimates.

\paragraph{Immersions.}
The following conventions agree with \cite{K4}. The collar
column comes first and the ordered basis is
$(1,\ii,\jj,\kk)$. In this appendix $p$ denotes the chain
parameter, independent of any dimension index.
Use $\Phi(a,b)y=ay\bar b$, $\widehat x=x/|x|$ and
$p=z_1+z_2\jj\in S^3$. Write $\zeta=2z_1\bar z_2$,
$x=|z_1|^2-|z_2|^2$, $Q_1=1$, $Q_3=1-|z_1z_2|^2$. For
$(n,\eps_n)=(1,2/25),(3,1/50)$ put
\[
\begin{aligned}
 W_n&=(\zeta,x\zeta^n),&
 b_n&=z_1^{2n}-\bar z_2^{\,2n},&
 \ell_n&=Q_n\operatorname{Re}((2z_1z_2)^n),\\
 m_n&=(\ell_n\zeta-nx\bar\zeta^{\,n-1}b_n,b_n),&
 N_n&=\widehat{m_n},&
 g_n&=W_n+\eps_n N_n .
\end{aligned}
\]
Here pairs are quaternions with complex coefficients on the left.
We use $|m_1|\ge\sqrt7/4$, $|m_3|\ge1/4$, and the unit normal
$-N_n$ to $g_n$ with
$\det[-N_n,Dg_n(p\ii),Dg_n(p\jj),Dg_n(p\kk)]>\eps_n/2$.
With the collar direction first, set
\[
 \psi_{g_n}(p,h)=g_n(p)-hN_n(p),\qquad
 \psi_{\rm std}=(1+h)p,\qquad \psi_{\rm inv}=(1+h)^{-1}\bar p .
\]
Use the following blocks in order. The last column gives the endpoint
$B(p)$ of a path from $T_1T_0^{-1}$, where $T_j=D\psi_j(p,0)$.
\[
\begin{array}{c|ccc}
 \text{multiplicity}&\psi_0&\psi_1&B(p)\\ \hline
 1&\psi_{\rm std}&\psi_{g_3}&\Phi(p^{-16},p^{-3})\\
 6&\psi_{g_1}&\psi_{\rm std}&\Phi(p^4,p^{-1})\\
 9&\psi_{\rm std}&\psi_{\rm inv}&\Phi(p^{-1},p)
\end{array}
\]

\paragraph{The path $\Lambda(p,t)$.}
We spell out the prescription of \cite[\S\S3--7]{K4}.
Concatenate consecutive stages on equal intervals using the step
$\beta$ of Section~\ref{stairs} in each rescaled time. In the last row
use $\Phi(e^{\ii\pi(1-t)}\bar p,p)$, since inversion has differential
$y\mapsto-\bar p y\bar p$. For the other rows first take the order
$(\psi_{\rm std},\psi_{g_n})$. Apply Gram--Schmidt to the four
columns above, writing the matrix as $B_n U$ with $U$ upper
triangular and positive on the diagonal. Contract $U$ linearly
to the identity in $B_n U L_p^{-1}$.

Set $Z_k=\widehat{z_1^k+z_2^k\jj}$,
$Z_k^-=\kk Z_k\overline{\kk}$ for $k>0$, and $Z_0^-=1$. Put
\[
 K_n=\Phi(\bar p Z_{n+1},\bar p Z_{n-1}^-),\qquad H=B_n K_n .
\]
In the basis $e=(1,\ii,\jj,\kk)$ form
$Q_{ab}=\tfrac14\tr(\Phi(e_a,e_b)^{\mathsf T}H)$ and let $r$
be its $\jj$-row, viewed as a column. For $H=\Phi(A,D)$ this
matrix is $AD^{\mathsf T}$ by orthogonality of the sixteen basis
operators \cite[Lemma~2.4]{K4}. The cited spin bounds give $|r|>0$ and
$\langle-\widehat r,c_n\rangle>-1$ for
$c_1=(1+\jj)/\sqrt2$, $c_3=1$. Thus take $D=-\widehat r$, $A=QD$.
Since $\langle A,-\jj\rangle=|r|$, normalized segments take
$(A,D)$ to $(-\jj,c_n)$ and then to $(1,1)$. This removes $H$
from $H K_n^{-1}L_p^{-1}$, leaving
$\Phi(\overline{Z_{n+1}},\overline{Z_{n-1}^-}p)$.

To turn $Z_2$ into $p^4$, put
$J(p)=\widehat{z_1^2+z_2\jj}$ and $V(p)=J(p(-\jj))\jj$.
Join $Z_2$ to $J(V(p))$ by a normalized segment. Their inner
product has positive numerator
$|z_1|^4+\sqrt{|z_1|^2+|z_2|^4}\,|z_2|^4$.
Replace $V$ by $J$ along $J(pq)\bar q$ with
$q=e^{-\jj\pi(1-t)/2}$. Replace both copies of $J$ by squaring.
For each copy normalize the following polynomial and run it backwards:
\[
 z_1^2-(1-t)|z_2|^2+
 \big(2(1-t)\operatorname{Re}z_1+t+2\ii t(1-t)\big)z_2\jj .
\]
The normalized endpoints in forward time are $p^2$ and $J(p)$.
The coefficient of $z_2\jj$ has positive imaginary part for
$0<t<1$, and when $z_2=0$ the first component is nonzero.
Composing the resulting homotopy with itself at equal times takes
$Z_4=Z_2\circ Z_2$ to $p^{16}$.
For $Z_2^-$ first move the conjugating $\kk$ to $1$ by a normalized
segment. These replacements give the first row and, for $n=1$,
$\Phi(p^{-4},p)$. In the second row invert the whole matrix path
pointwise and interchange the immersions as displayed.

\paragraph{The two charts in a block.}
With $E_p$ the product exponential at $(p,0)$ and $\eta=2^{-24}$ put
\[
 A_j(p,y)=\eta^{-1}\psi_j(E_p(\eta T_0^{-1}y)).
\]
On $[0,2/3)$ and $(1/3,1]$ respectively use
\[
\begin{aligned}
 &y+\beta(6t-1)(A_0-y),\\
 &A_1+\beta(6t-4)\big(\Lambda(p,\beta(12t-10))y-A_1\big).
\end{aligned}
\]
For $t\le5/6$ the matrix equals $T_1T_0^{-1}$, and for
$t\ge5/6$ the second chart is $\Lambda(p,\beta(12t-10))y$.
The two descriptions agree to all orders at $5/6$ by the
flatness of $\beta$. On the overlap the charts are $A_0,A_1$.
Their change is $X\mapsto\eta^{-1}\psi_1(\psi_{0,\rm loc}^{-1}(\eta X))$.
Use the inverse branch through the common exponential point.
It works throughout an open source neighbourhood by continuity
and is fixed as $p,t,y$ vary there.

\paragraph{A common radius.}
We verify these formulas for $|y|\le1$. We use Euclidean operator
norms. For the first three columns we differentiate the ambient
extensions at points of $S^3$. The last column holds for $|h|\le1/100$.
\[
\begin{array}{c|cccc}
 n & \|DW_n\|,\|D^2W_n\| & \|Dm_n\|,\|D^2m_n\|
   & \|DN_n\|,\|D^2N_n\| & \|D^2(\psi_{g_n}\circ E_p)\|\\ \hline
 1&6,14&10,26&16,310&84\\
 3&10,58&51,501&204,50500&2000
\end{array}
\]
Indeed $\zeta,x,2z_1z_2$ have bounds $(1,2,2)$ through order two,
$b_n$ has $(1,2n,2n(2n-1))$ by Cauchy--Schwarz, and $Q_3$ has
$(1,1,3)$. The product rule gives $(1,7,45)$ for $\ell_3$ and
the first two columns. Normalization has derivative bounds
$1/|u|,2/(\sqrt3\,|u|^2)$. In a unit direction
$a\widehat u+v$ with $v\perp u$ its second derivative times $|u|^2$
is $-|v|^2\widehat u-2av$, and polarization gives the same norm
bound for mixed directions. The first two derivatives of $E_p$
have norm at most one. Indeed its spherical part is
$\exp(Vp^{\mathsf T}-pV^{\mathsf T})p$ for $V\perp p$.
Differentiating the exponential inserts skew increments between
orthogonal factors, integrated once over the unit interval or in
both orders over a simplex of area $1/2$. For the last column
put $a_n=\eps_n+1/100$. The height component is linear.
Differentiating $W_n+(\eps_n-h)N_n$ after the exponential
therefore gives the bound
\[
  \|D^2W_n\|+a_n\|D^2N_n\|+2\|DN_n\|+
  \|DW_n\|+a_n\|DN_n\|.
\]
The two mixed height terms contribute $2\|DN_n\|$.
The sums are $41.90+32+7.44=81.34<84$ and
$1573+408+16.12=1997.12<2000$, respectively.
For the standard and inverse collars the corresponding bounds
are $5,8$.

The Hopf map $p\mapsto(\zeta,x)$ has differential of norm two,
as its squared speed on a tangent $v$ is
$4(|v|^2-\langle v,\ii p\rangle^2)$.
Writing $u=|\zeta|^2$ gives the tangential bound
$\|DW_n\|\le2\sqrt{1+u^n+n^2(1-u)u^{n-1}}$
by differentiating $x\zeta^n$. Thus $\|Dg_n\|$ is at most
$2\sqrt2+0.08\cdot16$ or $\sqrt{43}/2+0.02\cdot204$.
The normal column is orthogonal and unit, so the determinant
bound gives $\|D\psi_{g_n}(p,0)^{-1}\|\le
\max(1,2\|Dg_n\|^2/\eps_n)$, at most $425,5500$ respectively.
The standard and inverse differentials at $h=0$ are isometries.
In the three block types take collar half-widths
$2^{-21},2^{-14},1/100$, respectively. Each exceeds
$\eta\|T_0^{-1}\|$ and, for the two tube collars,
$|h|\|DN_n\|\|D\psi_{g_n}(p,0)^{-1}\|<1$.
Hence the required local inverses exist.

For $M_j$ the indicated second derivative bound and $J_j=T_jT_0^{-1}$,
\[
 \|(D_y A_j)J_j^{-1}-I\|
 \le\eta M_j\|T_0^{-1}\|\|T_j^{-1}\|\,|y|
 \le 2^{-24}\max(2000\cdot5500,84\cdot425^2)<1 .
\]
The same estimate holds in the interpolations with $J_j y$.
The remaining matrix path lies in $\GL_4^+(\R)$.

\paragraph{Stacking and descent.}
Use $t=16s-(r-1)$ in block $r$, precomposing both charts by the
product of all preceding endpoints, newest on the left. This is
an isometry and cancels in the change of charts. The first and last
formulas are constant in time for $t\le1/6$ and $t\ge11/12$,
respectively, so merge across each seam. The resulting charts
$F_i$, $0\le i\le16$, have domains
$s\in((3i-2)/48,(3i+2)/48)\cap I$, without triple overlaps.
The endpoint exponents sum to $(-16+24-9,-3-6+9)=(-1,0)$.
Hence $F_0=y$ for $s\le1/96$ and $F_{16}=\bar p y$
for $s\ge1-1/192$.

On $S^7$ take $s=\beta(3|w_2|^2-1)$,
$\widehat w_j=w_j/|w_j|$ and $p=\widehat w_1\overline{\widehat w_2}$
where defined. This $p$ is $\bar u$ in Section~\ref{cones}.
Use $G_i=(F_i(p,s,\widehat w_1v),z)$ on the
indicated domains. The end collars give $(\widehat w_1v,z)$
and $(\widehat w_2v,z)$, extending over
$w_2=0$ and $w_1=0$ respectively. All charts are invariant under
$(w,v,z)\mapsto(wq,\bar q v,z)$ for $q\in\Sp(1)$.
They therefore give a smooth lift of $\xi$ with the original
changes times the identity.

Apply Theorem~\ref{relative}(3) with $S=1$. The strict bounds
above give the input on the entire open unit ball. The first
step of Section~\ref{retain} therefore retains all seventeen
charts and their transitions for $3/4\le r\le1$ and $|y|<1$.
Only for passage to $D^8\times\R^5$ do we restrict this extension
to $|y|<3/4$ and precompose with $C$ from Section~\ref{retain},
using $S=3/4$, $R=9/16$, $R'=5/8$ and $b_0=1/4$.
Since $C$ is the identity for $|y|\le9/16$, the same formulas
hold on a neighbourhood of $|y|\le1/2$ throughout the prescribed
collar. This proves Corollary~\ref{prescribed}.

\section*{Scope of verification}

The construction and the estimates in this article are specified
in the text. Finite checks of sample charts, derivatives, overlap
identities and integer inequalities were made separately.
They do not certify the full recursive construction. The optional
input in Appendix~\ref{seed} uses the external estimates identified
there. The two main theorems do not depend on those computations.


\end{document}